\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Predicting mixing from a rooted ball},pdfauthor={Mack Grenfell},pdfsubject={Random walks, Ramanujan graphs and mixing times},linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\usepackage{booktabs}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Predicting mixing from a rooted ball\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 30 December 2026\par}
\vspace{14pt}
How much of a Markov chain must one see near a starting point to
predict its distance from equilibrium? We give two local tests,
explicit predictors and matching examples. In the examples the two
starts belong to the same expander, so even revealing the full list
of eigenvalues cannot resolve the ambiguity.\par
\vspace{10pt}
\textbf{A case of the main result.}
Consider symmetric irreducible chains on $n$ points of bounded
support degree. Put $L=\log n$. Supply the period, $n$ and a fixed
bound $\rho<1$ on the absolute nontrivial eigenvalues. Compare
with uniform measure on the allowed class. Let $2\le p\le\infty$,
$t\asymp L$ and write $u=\log(1/\xi)$ for relative tolerance $\xi$.\par
\vspace{7pt}
Suppose the principal matrix on a ball of radius $O(\sqrt L)$
admits a unit vector with root coordinate at least a fixed positive
constant and Rayleigh quotient at least $\rho-Cs/L$.
For $s\ge1$, sufficiently small $\xi$ and $s+u\le cL$, the
worst-case radius for predicting the $L^p$ distance is of order
\[
 \boxed{\displaystyle\sqrt{L(s+u)}} .
\]
For $s\to\infty$, bounded additive error in the mixing time costs
radius of order $\sqrt{Ls}$. Without such information, two roots
can agree to radius $cL$ and have mixing times differing by $c'L$.
Theorems~\ref{thm:local} and \ref{thm:lower} give the quantifiers.
These are information bounds. Computing the local data need not
be cheap.\par
\vspace{10pt}
\textbf{A second regime.}
A comparison of short polynomial columns across scales,
\eqref{eq:test}, gives a different sharp radius for relative precision,
with $F=(1/2-1/p)\sqrt L$, for sufficiently small $\xi$ and $u\le cL$.
\[
 \boxed{\displaystyle\sqrt{L\{\log(2+F)+u\}}} .
\]
At $p=2$ this removes a logarithmic factor. For $F\to\infty$,
two roots of one simple $32$-regular expander show why the factor
returns. At $p=2$ we determine even the sharp coefficient of the
logarithmic time ambiguity below radius $\sqrt L$.\par
\vspace{10pt}
\textbf{Consequences.}
The second test holds on every fixed-degree Ramanujan graph.
Even there, tree balls of radius $c\log L$ can hide an
$\Omega(\log L)$ time difference for every $p\ge2$.
Below two, bounded time error on these graphs needs only radius
$O(\min\{\sqrt L,1/(2-p)\})$ away from one. We also give a
transition formula as $p\downarrow1$ under a spectral and volume
condition and locate the $L^p$ windows, $p\ge2$, at all starts of
random lifts of a fixed weighted graph of minimum degree three.\par
\vspace{10pt}
\textbf{A boundary of this theory.}
For nonuniform walks on coloured graphs, matching all profiles
above and at two to polynomial relative accuracy can coexist
with a total variation time gap of order $\log n$.
The companion paper \emph{Ramanujan weights and mixing} gives
this construction and the sharp radius near two from below.\par
\endgroup
\newpage

\section{The questions and the precedents}

A local prediction problem depends on the information allowed to
the observer. We supply the stationary mass of the start, the period
and a spectral enclosure, together with fixed parameters of a class.
The observation is a weighted rooted ball. It may be used to form
a principal matrix, its eigenvectors or polynomial columns.
A test at a prescribed radius can be checked there. If the radius
under discussion is smaller than that of a test, membership in
the class is a promise. In all lower bounds the two possible
inputs obey the same promises. Our question concerns distance
from a specified start. Uniform estimates can be maximized when
one has the corresponding information at every start.

There are two separate difficulties. A long power admits a short
polynomial approximation, but its centered column can be much
smaller than the operator norm. Even a relative estimate for the
column need not immediately give a time estimate if its norm can
linger near a level. Sections~\ref{sec:reverse-heat} and
\ref{sec:local} address the two issues by comparing successive
measurements of positive heat and transferring a centered row to
a killed walk. Section~\ref{sec:lower} gives a matching obstruction.
Sections~\ref{sec:radiuspositive}--\ref{sec:sharp} exploit additional
structure at several scales. The remaining sections treat changes
of the metric and random covers.

\paragraph{Polynomial and return methods.}
Carne's transmutation formula \cite{carne} and the monomial
approximation of Sachdeva and Vishnoi \cite[Chapter~3]{sv}
give the fair-sign expansion and Gaussian truncation used below.
Polynomial localization for functions of sparse matrices is also
classical \cite{benzi}. Benjamini \cite[Lemma~6]{ben} uses the
same first-kind truncation, with the trivial modes separated,
to compare returns with those on the tree for vertex-transitive
Ramanujan graphs of logarithmic girth. In particular, the absolute
approximation in Lemma~\ref{lem:compare} is a direct use of a known
method. The return identity
$D_2(x,t)^2=P^{2t}(x,x)/(d\pi(x))-1$ follows from reversibility.
Lyons and Oveis Gharan \cite{lyons} relate root spectral mass,
returns and mixing estimates. Chen and Saloff-Coste \cite{cs2}
characterize $L^2$ cutoff from spectral data of the starting law.
We seek a relative estimate before those weights or a return at
time $2t$ are available. The multiscale approximation in
Theorem~\ref{thm:filter} bounds each truncation error against
the norm of the remaining power.

\paragraph{Cutoff and sensitivity.}
Chen and Saloff-Coste \cite{cs} give general $L^p$ cutoff and
window criteria. The issue here is the location and shape from
a single root, uniformly even for changing $p$. The forward
measured-heat inequality below is due to Sa\u glam
\cite[Theorem~1.3]{saglam}. His Theorem~1.4 relates three
same-parity measurements by a truncated log-convexity inequality.
We bound the preceding measurement using only the present one
and a norm bound. The threshold for the preceding measurement
to vanish is exact. Perturbation examples of Ding and Peres,
Hermon, and Hermon and Peres \cite{dp,hermon,hp} show sensitivity
of mixing and cutoff to changes in weights. Our examples instead
measure the error left by a prescribed observation radius on
a single chain. Distributed estimation by sampling walks
\cite{distributed} has a different information model.

\paragraph{Graphs and covers.}
Lubetzky and Peres \cite[Theorem~1 and Proposition~6]{lp}
give the Gaussian total variation profile and leading $L^p$
times on regular Ramanujan graphs, with $O(\log\log n)$ error
in the fixed-$p>1$ estimates. Bordenave and Lacoin \cite{bl}
study entropic cutoff on covered expanders using spectral
convergence. Conchon--Kerjan \cite{ck} proves total variation
cutoff for random weighted lifts, allowing nonreversible walks.
Our lift theorem treats reversible bases and $p\ge2$ to bounded
additive error. It uses a quantitative random permutation theorem,
not just qualitative convergence.

We build directly on the two drafts \cite{mix,simple}.
The former gives bounded-error fixed-$p$ times below two and
total variation and entropy estimates in the regular and
two-degree settings. The latter proves a rooted predictor in
radius $O(\sqrt{L\log L})$ above and at two and uniform
worst-start estimates on both sides of two. We use its ideas of
centering a short polynomial and translating blocks of indices.
The improvements here include a smaller radius at and near two,
a single-root correction below two, a transition through $p=1$
under general spectral and volume conditions, and sharp radius
bounds on larger classes. The arguments below do not assume
the correctness of those drafts.

\section{A reverse inequality for measured heat}\label{sec:reverse-heat}

The following estimate controls how fast an off-diagonal heat measurement can
\emph{increase}. The forward inequality in the display is due to
Sa\u glam \cite[Theorem~1.3]{saglam}. We include its short entropy argument
to compare the two directions.

\begin{theorem}\label{thm:heat-reverse}
Let $B$ be a finite, symmetric, entrywise nonnegative matrix of Euclidean
operator norm at most one. Take nonnegative Euclidean unit vectors $f,g$,
write $u_j=\langle f,B^jg\rangle$, and suppose $t\ge2$ and $u_t>0$.
With $s=\log(1/u_t)$ one has
\[
 \frac{u_{t-2}}{u_t}\ \ge \left(1-\frac{s}{(t-1)\log 2}\right)_+^2,
 \qquad
 \frac{u_{t+2}}{u_t}\ \ge\ e^{-2s/t}.
\]
In particular, when $s=o(t)$ both adjacent ratios are
$1+O(s/t)$, with absolute constants.
\end{theorem}

\begin{proof}
Give each path $x_0,\ldots,x_t$ probability
\[
 u_t^{-1} f(x_0)\,B(x_0,x_1)\cdots B(x_{t-1},x_t)\,g(x_t).
\]
Write $\mu_i$ for its marginals and $q_i,r_i$ for its one-step
conditional laws going forwards and backwards from time $i$, respectively.
This path law is Markov in both directions by factorization.
Take $h>0$ with $Bh\le h$, using a Perron vector on each component.
Set $K(v,w)=B(v,w)h(w)/h(v)$, sending any missing mass to a cemetery state.
Use natural logs for relative entropy $D$. Then
\begin{align*}
 &\sum_{i=0}^{t-1}\mathbb E_{\mu_i}D(q_i\Vert K)
 +\sum_{i=1}^t\mathbb E_{\mu_i}D(r_i\Vert K)\\
 &\hspace{14mm}=2s-D(\mu_0\Vert f^2)-D(\mu_t\Vert g^2)\le 2s.
\end{align*}
Indeed the product of forward conditional probabilities is the path
probability divided by $\mu_0(x_0)$, and the backward product is the
same with $\mu_t(x_t)$. In the product of the two reference likelihoods
the $h$ factors cancel and symmetry gives $\prod_j B(x_j,x_{j+1})^2$.

For $1\le i<t$ set
$H_i(v)=\sum_w\sqrt{q_i(v,w)r_i(v,w)}$.
For probability laws $a,b,k$ one has
\[
 2\log 2\left(1-\sum_w\sqrt{a(w)b(w)}\right)
 \le D(a\Vert k)+D(b\Vert k).
\]
The right side is minimized at $k=(a+b)/2$, by subtracting
$2D((a+b)/2\Vert k)$. With $z=(a(w)-b(w))/(a(w)+b(w))$ it suffices to show
\[
 (1+z)\log(1+z)+(1-z)\log(1-z)
 \ge 2\log 2\,(1-\sqrt{1-z^2}).
\]
For $0<z<1$ the ratio of the derivatives of the left side and
$1-\sqrt{1-z^2}$ equals $2y/\sinh y$ with $z=\tanh y$.
It decreases, so the ratio of the functions decreases to $2\log 2$.
Evenness and continuity finish the verification.
Consequently $\mathbb E_{\mu_i}H_i\ge 1-s/((t-1)\log 2)$ at some interior time.

Write $F_j=B^jf$, $G_j=B^jg$, with products and square roots of vectors
taken coordinatewise. From
$\mu_i(v)=F_i(v)G_{t-i}(v)/u_t$ and the conditional probabilities
\[
 q_i(v,w)=\frac{B(v,w)G_{t-i-1}(w)}{G_{t-i}(v)},\qquad
 r_i(v,w)=\frac{B(v,w)F_{i-1}(w)}{F_i(v)}
\]
on the support of $\mu_i$, we obtain
\[
 u_t (\mathbb E_{\mu_i}H_i)^2
 \le u_t\mathbb E_{\mu_i}H_i^2
 =\left\| B\sqrt{F_{i-1}G_{t-i-1}}\right\|_2^2
 \le \langle F_{i-1},G_{t-i-1}\rangle=u_{t-2}.
\]
Outside that support the vector under the norm vanishes by nonnegativity.
This proves the first assertion.

For the forward inequality choose an edge time $i$ for which the sum
of the two conditional entropies on that edge is at most $2s/t$.
After the transition $i\to i+1$, insert an independent backward
transition by $r_{i+1}$ and then a forward transition by $q_i$,
each conditionally on the current state. The marginals at the inserted
times are $\mu_i,\mu_{i+1}$, so the rest of the path can continue with
the original forward kernels. Against the unnormalized weight
$f(x_0)\prod_j B(x_j,x_{j+1})g(x_{t+2})$, the expected log likelihood
ratio of this longer path law is at most $s+2s/t$.
Indeed each original transition has the same pair marginal,
and the added log ratios against $B$ sum in expectation to those
against $K$ since the endpoint marginals of the insertion agree.
Normalizing the weight and using nonnegativity of relative entropy gives
$-\log u_{t+2}\le s+2s/t$.

For the last assertion apply the backward inequality at $t+2$,
using $-\log u_{t+2}\le (1+2/t)s$.
Apply the forward one at $t-2$, which is positive for large $t$,
using $-\log u_{t-2}\le s+O(s/t)$.
\end{proof}

The zero threshold in the reverse estimate is exact.
On the path $0,\ldots,t$ take the symmetric form of simple random walk
with deterministic reflection at both ends and $f=e_0,g=e_t$.
The endpoint stationary masses agree, so $u_t=2^{1-t}$ and $u_{t-2}=0$.
The order $s/t$ is also necessary arbitrarily close to the spectral
edge. For simple random walk on a cycle of length $4t+10$, take two
points at distance $d\equiv t\pmod 2$, where
$d=o(t)$ and $d/\sqrt{t\log t}\to\infty$.
Then $u_t=2^{-t}\binom{t}{(t-d)/2}$, so
$s\sim d^2/(2t)$ by Stirling's formula and
\[
 \frac{u_{t-2}}{u_t}=\frac{t^2-d^2}{t(t-1)}
 =1-(2+o(1))s/t.
\]

\begin{corollary}\label{cor:heat-functional}
Let $N$ be a norm on real vectors satisfying $N(z)=N(|z|)$ and
$N(z)\le\|z\|_2$. For a nonnegative unit vector $f$ put
$V_j=N(B^jf)$. All conclusions of Theorem~\ref{thm:heat-reverse}
hold for $V$ in place of $u$.
\end{corollary}
\begin{proof}
Choose a dual unit vector realizing $V_t$ and take its coordinatewise
absolute value. Its Euclidean norm $c$ is at most one by the bound on
$N$. Dividing by $c$ gives a test $g$ with $u_t=V_t/c\ge V_t$,
and $V_j\ge c u_j$ at every time. Apply the two lower bounds and then
the same reverse comparisons as in the theorem.
\end{proof}

\begin{corollary}\label{cor:heat-cont}
Let $A$ be a finite real symmetric matrix with nonnegative off-diagonal
entries and $\lambda_{\max}(A)\le 0$. Set
$V(t)=N(e^{tA}f)$ with $N,f$ as in
Corollary~\ref{cor:heat-functional}, or $V(t)=\langle g,e^{tA}f\rangle$
for a nonnegative Euclidean unit vector $g$.
Where $V(t)>0$ and $t>0$ put $s(t)=-\log V(t)$. For $b\ge a>0$,
\[
 (b/a)^{-1/\log 2}s(a)\le s(b)\le (b/a)s(a).
\]
\end{corollary}
\begin{proof}
Adding a scalar matrix makes $A$ entrywise nonnegative, so $e^{rA}$
is entrywise nonnegative for $r>0$ and its support is independent of
$r$. The spectral bound makes it a contraction.
Assume $V$ is positive for one, hence every, positive time.
Then $s$ is locally Lipschitz. Apply the two discrete inequalities with
$B=e^{tA/m}$ at step $m$, giving
\[
 s(t+2t/m)\le (1+2/m)s(t),\qquad
 s(t-2t/m)\le s(t)-2\log\left(1-\frac{s(t)}{(m-1)\log 2}\right)
\]
for large $m$. At differentiability points let $m\to\infty$ to get
$-s(t)/\log 2\le ts'(t)\le s(t)$. Integrate the inequalities for
$t^{1/\log 2}s(t)$ and $s(t)/t$.
\end{proof}
\section{What a rooted ball tells us}\label{sec:local}

Let $P$ be an irreducible finite reversible transition matrix, $\pi$
its stationary law and $d\in\{1,2\}$ its period. At time $t$ compare
the walk from $x$ with $\nu_t=d\pi$ restricted to the class allowed
by time and start. For $1\le p\le\infty$ put
\[
 D_p(x,t)=\|P^t(x,\cdot)/\nu_t-1\|_{L^p(\nu_t)},\qquad
 t_{p,x}(\epsilon)=\min\{t:D_p(x,t)\le\epsilon\}.
\]
All distances decrease weakly by conditional expectation under the
reference chain. We use natural logarithms. Write
\[
 \mu(y)=\pi(y)/\pi(x),\quad N=1/(d\pi(x)),\quad L=\log N,\quad
 \alpha=1-1/p,\quad A_{ij}=\sqrt{\pi(i)/\pi(j)}P_{ij}.
\]
A rooted ball records the induced kernel, including holding
probabilities, with the original weights, without renormalization.
Detailed balance along paths recovers $\mu$ there.
Write $E$ for the orthogonal projection of $A$ onto the eigenvalues
of modulus one. The global inputs here are $N,d$, a bound
$\|A(I-E)\|\le\rho$ with $\rho$ in a fixed compact subinterval
of $(0,1)$, and fixed class constants. We take $L\to\infty$.
In this section suppose $\mu\ge c_*>0$ and
$\mu(B_j(x))\le C_* e^{C_*j}$ for all $j$.
Uniform chains of bounded support degree satisfy both conditions.

Put $|v|_{p,x}=\|v/\sqrt\mu\|_{L^p(\mu)}$ for column vectors.
Conjugation gives
\[
 D_p(x,t)=N^\alpha |A^t(I-E)e_x|_{p,x}.
\]
Indeed the column before conjugating back is the centered
probability at $y$ divided by $\sqrt{\mu(y)}$. The norm is bounded
by $C\|v\|_2$ for $p\ge2$, uniformly including infinity.
On a ball of mass $V$ it is bounded by $V^{1/p-1/2}\|v\|_2$ for
$p\le2$.

\begin{lemma}\label{lem:compare}
Let $B$ be the principal submatrix of $A$ in $B_R(x)$, with
vectors extended by zero. If $R\le c_1 L$ and $t\asymp L$, then
\[
 \rho^{-t}\|A^t(I-E)e_x-B^t e_x\|_2
 \le C \big(e^{-R^2/(2t)}+e^{-cL}\big).
\]
Here $c_1$ may be chosen sufficiently small in terms of the class.
The same argument compares with an infinite symmetric extension of
norm at most $\rho$ agreeing through radius $R$.
\end{lemma}
\begin{proof}
For a unit vector supported on the ball the squared component on
constants is at most $\pi(B_R(x))$. The negative trivial eigenvalue
only decreases the quadratic form. Thus by nonnegativity
$\|B\|\le\rho'=\rho+\pi(B_R(x))=\rho+O(e^{-cL})$.
For a sum $S_t$ of $t$ fair signs, the first-kind Chebyshev
identity $z^t=\mathbb E T_{|S_t|}(z)$ follows by writing
$z=\cos u$ and then by polynomial identity. Dropping degrees above
$R$ has error at most $2e^{-R^2/(2t)}$ on $[-1,1]$ by the exponential
moment bound $\cosh u\le e^{u^2/2}$. Use scale $\rho'$ in both
operators. The short columns agree and the short projection costs
at most $N^{-1/2}\exp(R\operatorname{arcosh}(1/\rho'))$ since
$\|Ee_x\|_2^2=1/N$. Finally $(\rho'/\rho)^t=1+O(e^{-c'L})$.
For an infinite extension use scale $\rho$ directly.
\end{proof}

\paragraph{A check at the root.}
Here is a flexible local hypothesis with cost parameter $s\ge1$.
In a ball of radius $r_0$ let $B_0$ be the principal matrix. Require
\begin{equation}\label{eq:check}
 \big\|\mathbf1_{[\rho-C_0s/L,\infty)}(B_0)e_x\big\|_2^2
 \ge e^{-C_0s}.
\end{equation}
Only an eigensystem of this small matrix is involved. In particular
a unit vector supported there with coordinate of modulus at least
$c>0$ at $x$ and Rayleigh quotient at least $\rho-C s/L$ suffices
after increasing $C_0$. Indeed $\|B_0\|\le\rho+O(e^{-c'L})$
for $r_0\le c_1 L$, so the vector has norm at most $c/2$ below
the indicated interval if $C_0$ is large. The criterion also allows
polynomially small coordinates of actual local eigenvectors when
$s$ is of order $\log L$.

\begin{theorem}\label{thm:local}
Assume \eqref{eq:check}, $r_0\le c_1 L$ and $1\le s\le c_2 L$
for sufficiently small $c_2$. Fix a compact interval of times
$t/L$ in $(0,\infty)$. For $2\le p\le\infty$ and
$r_0\le R\le c_1L$ the explicit estimate
$\widehat D_p(x,t)=N^\alpha |B^t e_x|_{p,x}$ satisfies
\begin{align}
 e^{-Cs}\le \frac{D_p(x,t)}{N^\alpha\rho^t}&\le C,\label{range}\\
 \left|\frac{\widehat D_p(x,t)}{D_p(x,t)}-1\right|
 &\le C\exp(Cs-cR^2/L),\label{precision}\\
 \left|\log\frac{D_p(x,t+2)}{\rho^2D_p(x,t)}\right|&\le Cs/L .
 \label{ratio}
\end{align}
In particular for $s=o(L)$ the profile is geometric on each parity,
with relative error $o(1)$ through shifts $o(L/s)$.
All constants are uniform over the starts and the norms in this range.
\end{theorem}
\begin{proof}
At even $t$, \eqref{eq:check} gives
$(B_0^t)_{xx}\ge\rho^t e^{-Cs}$. The same lower bound holds for
the larger killed matrix by path inclusion. For odd $t$ use
$(B^{t+1})_{xx}=\sum_y P_{xy}(B^t e_x)_y/\sqrt{\mu(y)}$
with the sum over the ball, and $\mu\ge c_*$. Thus
$|B^t e_x|_{p,x}\ge\rho^t e^{-C's}$ in both cases.
At $R=\lfloor c_1L\rfloor$, Lemma~\ref{lem:compare} transfers this
to the true centered norm for small $c_2$. The spectral bound gives
the other direction. Now apply the lemma at general $R$ to obtain
\eqref{precision}.

For \eqref{ratio} use the large ball again, and apply
Corollary~\ref{cor:heat-functional} to $B/\rho'$ and
$|\cdot|_{p,x}/\max(1,c_*^{-1/2})$. The negative log of the resulting
norm at either time is at most $Cs$. The two bounds of
Theorem~\ref{thm:heat-reverse} therefore control the log ratio
by $O(s/L)$, taking $c_2$ sufficiently small. The exponentially
small errors in the transfer and in $\rho'$ are absorbed.
\end{proof}

\paragraph{Reading off times.}
Fix $\epsilon>0$, let $\ell=\log(1/\rho)$ and
$m$ be a nearest even integer to $\alpha L/\ell$. Use the theorem
on a fixed interval with all these $m/L$ in its interior.
By \eqref{range} the true time is within $O_\epsilon(s)$ of $m$.
For $R\ge\max(r_0,C\sqrt{Ls})$ the first predicted crossing in
this interval is correct to $O_\epsilon(1)$ steps, by
\eqref{precision} and the strict two-step contraction in \eqref{ratio}.
Indeed the relative error is at most $1/2$ for $C$ large, and
a bounded number of two-step shifts separates the two bracketing
levels. Monotonicity of the true distance handles all earlier times.
If $s=o(\sqrt L)$ the single evaluation
\[
 m+\ell^{-1}\log(\widehat D_p(x,m)/\epsilon)
\]
suffices to bounded error by summing \eqref{ratio}. In continuous
time we will obtain an error tending to zero. For discrete steps
an arbitrarily small relative error need not decide on which side
of an integer the crossing falls.

\paragraph{Sharpness of the dependence on the two parameters.}
For a fixed relative tolerance $\xi$ sufficiently small, or
$\xi\downarrow0$, write $u=\log(1/\xi)$. In classes with
$r_0\le C\sqrt L$, the worst-case radius up to constant factors
for relative accuracy $\xi$ at times $t\asymp L$ is
\begin{equation}\label{eq:minimax}
 \sqrt{L(s+u)}\qquad (1\le s,\quad s+u\le c L).
\end{equation}
The upper bound holds in every class above. For necessity it suffices
to fix the class constants large enough to include
Theorem~\ref{thm:lower}. Its examples have $L\asymp H$. For $s\ge u$
use \eqref{slow} at radius a small multiple of $\sqrt{Hs}$.
For $u>s$ use \eqref{accuracy} with construction parameter one
and radius a small multiple of $\sqrt{Hu}$. In either case the
two relative error intervals are disjoint. The time can be chosen at
the fast transition. For bounded additive time prediction and
$s\to\infty$, the optimal order is $\sqrt{Ls}$ by the time
separation there. For bounded $s$, \eqref{range} alone locates the
time to bounded error with radius zero given the promise.
Even without a local promise, balls of radius $O(L)$ determine the
mixing time at fixed accuracy by computing the exact rows up to
the spectral upper bound. The examples with $s=c_0H$ require
linear radius and give a linear time ambiguity below that scale.
\section{The cost of an unseen change in transition probabilities}\label{sec:lower}

We construct two roots of the \emph{same} weighted graph. A change of
order $s/\log n$ in transition probabilities outside the common ball
can move the mixing time by order $s$. The construction also detects
relative errors exponentially small in the squared radius divided by
time. All constants in this section are absolute.

\begin{theorem}\label{thm:lower}
Fix $\rho=1-1/128$. For every sufficiently large integer $H$,
$1\le s\le c_0 H$ and integer $0\le r\le c_0 H$ there is a symmetric
aperiodic stochastic matrix with uniform stationary law on
$n=4(4^{H+1}-1)/3$ states, bounded support degree, all positive
entries bounded below by an absolute constant and exact second
eigenvalue $\rho$. Its spectrum is nonnegative.
Two roots $x,y$ have identical weighted balls of radius $r$.
Both have a unit vector supported in radius $\lceil\sqrt H\rceil$
with root coordinate at least $c$ and Rayleigh quotient at least
$\rho-C s/H$.
Set $b=\rho-s/H$, $\alpha=1-1/p$. Simultaneously for $2\le p\le\infty$
and $50H\le t\le 300H$,
\begin{align}
 c n^\alpha b^t\le D_p(x,t)&\le C n^\alpha b^t,\label{fast}\\
 \frac{D_p(y,t)}{D_p(x,t)}
 &\ge c\exp(c s-C r^2/H).\label{slow}
\end{align}
For $s=1$ there is the further bound
\begin{equation}\label{accuracy}
 \frac{D_p(y,t)}{D_p(x,t)}\ge 1+c\exp(-C r^2/H).
\end{equation}
In particular for every fixed $\epsilon>0$,
\[
 t_{p,y}(\epsilon)-t_{p,x}(\epsilon)\ge
 c s-Cr^2/H-O_\epsilon(1).
\]
\end{theorem}

Take $c_0>0$ sufficiently small. By \eqref{fast}
the fast time is $\alpha\log n/\log(1/b)+O_\epsilon(1)$,
strictly inside the displayed time interval with a linear margin.
For the last assertion about times, use \eqref{slow} and \eqref{fast}
at the fast centre plus $c' s-C'r^2/H-O_\epsilon(1)$,
rounding down, with $c'$ sufficiently small and $C'$ sufficiently
large. The interval still contains this time after decreasing $c_0$.

\subsection{Two trees and a common boundary}
Write $g=1-b$ and $\delta=s/H$. Use two rooted four-ary trees
of height $H$. On the first tree every edge from level $i$ to $i+1$
has transition probability $a_i$ in each direction. Take
$k=\lceil\log H/(4\log(4/3))\rceil$ and put
\[
 h_i=(3/4)^i\quad(0\le i<k),\qquad
 h_i=h_k=2^{-k}\sum_{j<k}2^j h_j\quad(i\ge k).
\]
Then $h_k\asymp H^{-1/4}$, $h_k/h_{k-1}<3/2$ and
$\sum_{i\le\sqrt H}h_i^2=O(1)$. Define
\[
 a_i=\frac{g\sum_{j=0}^i 2^j h_j}{2^{i+1}(2h_i-h_{i+1})}.
\]
In particular $a_i=g$ for $i\ge k$ by summing the geometric tail.
For $i<k$ the sum in the numerator divided by $2^ih_i$ lies
between one and three. Thus $g/4\le a_i\le3g$ everywhere.
Let $R=\max\{r+1,\lceil 2\sqrt H\rceil\}$. On the second tree
use $a_i'=a_i-\delta\mathbf1_{i\ge R}$.
Join the leaves by a single regular expander on their union.
Give its random walk weight $1/4$ at each leaf.
We need only a fixed degree and second eigenvalue at most $1/2$
for this walk, available for every sufficiently large even order
by Friedman's theorem \cite{friedman}. Fill each row with a holding
probability. All holding probabilities exceed $1/2$.

The symmetric matrix of the infinite first tree on normalized
indicators of levels is the tridiagonal matrix $J$ with diagonal
$1-a_{i-1}-4a_i$, $a_{-1}=0$, and entries $2a_i$ across link $i$.
Put $(Df)_i=2f_i-f_{i+1}$, so $J=I-D^*\operatorname{diag}(a_i)D$.
The choice above gives $Jh=bh$ by differencing the numerator sums.
Thus $J\le bI$ in quadratic form, by the identity
\[
 \langle h u,(bI-J)h u\rangle
 =\sum_{i\ge0}2a_i h_i h_{i+1}(u_{i+1}-u_i)^2
\]
for finitely supported $u$. The corresponding $J'$ for the second
tree satisfies $I-J'\ge (1-\delta/g)(I-J)$ since $a_i=g$ on
every changed link. Thus $J'\le\rho I$, and both operators are
positive semidefinite by laziness on the original trees.

The same bound holds off constants for the finite double tree.
Indeed on either tree before changing the weights, use
$F(v)=2^{-i}h_i$ on level $i$. The tree Laplacian applied to $F$,
divided pointwise by $F$, is $g$ at every internal vertex and $-g$
at a leaf. Expanding squares as in the identity above therefore
bounds the tree energy below by $g$ times the interior squared
norm minus $g$ times the leaf squared norm. Multiplication by
$1-\delta/g$ gives a common lower bound for the two trees.
On the codimension-one space of vectors summing to zero on the
union of the leaves, the leaf edges add at least $1/8$ times
the leaf squared norm. The min--max principle gives the claim.

Finally take the tensor product of this finite chain with the
symmetric two-state walk with eigenvalues $1,\rho$. The second
eigenvalue is now exactly $\rho$, and the two starts use the same
second coordinate. This operation preserves the matching balls.
For the asserted local vectors, take $hu$ in radial coordinates,
where $u$ is one up to half the specified radius and decreases
linearly to zero by that radius. Its squared norm is between one
and a constant, and the displayed energy is $O(1/H)$. Tensor with
the constant unit vector and normalize. All points of this support
are within the specified radius by the holding probabilities.

\subsection{Getting out to the altered levels}
In radial coordinates the counting norm on the tree is
\[
 M_p(f)=\left(\sum_{i\ge0}4^i|2^{-i}f_i|^p\right)^{1/p}
 \le\|f\|_2
\]
with the maximum convention. For $F_j=b^{-j}J^j e_0$ we claim
\begin{align}
 (F_j)_0&\ge c\qquad (0\le j\le 300H),\label{rootbound}\\
 (DF_j)_i&\ge c H^{-1/4}\exp(-Ci^2/H)
 \quad(k\le i\le c_1H,\ c_2H\le j\le 300H).\label{grad}
\end{align}
Here $c_2>0$ can be any fixed small constant, with $c_1$ and the
other constants chosen accordingly. For \eqref{rootbound}, the unit
vector just constructed before tensoring has coordinate at least $c_3$
at zero and energy $O(1/H)$ for $bI-J$. Its projection below
$b-C_3/H$ has norm at most $c_3/2$ for $C_3$ large. Thus $e_0$
has norm at least $c_3/2$ in the complementary spectral interval.
Integrate the nonnegative powers there.

Conjugate $J/b$ by $h$, obtaining the stochastic kernel
$K(i,l)=J(i,l)h_l/(b h_i)$. It has holding probabilities above
$1/2$ and is therefore stochastically monotone, by comparing
the upper tails from adjacent states. Thus
$(F_j)_i=h_i K^j(i,0)$ and $(DF_j)_i\ge (F_j)_i/2$ at all levels.
For $i\ge k$, up to hitting $k$ the chain is a lazy symmetric
walk with jump probabilities $2g/b$ each. It hits $k$ by time
$\lfloor j/3\rfloor$ with probability at least
$c\exp(-Ci^2/H)$. Indeed the free walk can end in an interval of
length $\sqrt H$ below $k$. Condition on a number of moves within
two standard deviations of the mean, then sum the ordinary binomial
lower bound from Stirling over this interval on the allowed parity.

Starting from $k$, the probability of hitting zero before $k+1$
is bounded below. Indeed the conductances
$C_i=h_i^2 K(i,i+1)$ are comparable to $h_i^2$, so
$C_k^{-1}/\sum_{i=0}^k C_i^{-1}\ge c$ by the geometric progression.
This is the hitting probability by summing the constant current
equation. The mean time to hit either end is $O(\sqrt H)$.
Reflecting at $k$ by holding instead of jumping to $k+1$,
the mean time from $k$ to zero is
$\sum_{i<k}C_i^{-1}\sum_{l=i+1}^k h_l^2$, by summing the first-step
equations for the mean differences. This bounds the exit time and
is $O(\sqrt H)$ even by bounding each inner sum by a constant.
Markov's inequality and \eqref{rootbound} now prove \eqref{grad}.

\subsection{Amplification and precision}
To see the gain in the second tree, reserve $m=\lfloor\eta t\rfloor$
steps at each end for travel, with $\eta>0$ a sufficiently small
absolute constant. Entrywise $J'\ge(1-\delta/g)J$.
On an interval $I$ of $\lceil\sqrt H\rceil$ consecutive levels
starting at $R+2$, the restriction of $J'$ has constant diagonal
$1-5(g-\delta)$ and off-diagonal $2(g-\delta)$. Its top eigenvalue is
at least $\rho-C/H$ by the sine formula, with a positive unit
eigenvector of sum at least $cH^{1/4}$.
Keep paths remaining in $I$ for the middle steps. By symmetry,
positive semidefiniteness of this restriction and the proof of
\eqref{grad} (which also bounds $(F_m)_i$ below),
\[
 (J'^t)_{00}\ge c b^{2m}(1-\delta/g)^{2m}
       (\rho-C/H)^{t-2m}\exp(-Cr^2/H).
\]
For example, take $\eta=1/1024$ and $c_2=10\eta$ in
\eqref{grad}. For small $c_0$, $\log(1-\delta/g)\ge-256\delta$
and $\log(\rho/b)\ge\delta$. Hence the bound is at least
$c b^t\exp(cs-Cr^2/H)$. Choose $c_0$ after $c_1$ so the travel
estimate applies at $m$. On the first tree
$c b^t\le M_p(J^t e_0)\le b^t$ by \eqref{rootbound}.

We need more for precision, as a constant factor would hide an
exponentially small difference. Suppose $s=1$. Let $v$ be a
nonnegative supporting functional for $M_p$ at $F_t$, in radial
Euclidean coordinates. For $p<\infty$ take
\[
 v_i=2^i\big(2^{-i}(F_t)_i/M_p(F_t)\big)^{p-1},
\]
and for $p=\infty$ take $v=e_0$. The densities
$2^{-i}(F_t)_i$ decrease by a factor at most $3/4$ at every
step. Thus $v_0\ge c$ uniformly, since
$(M_p(F_t)/(F_t)_0)^p\le\|F_t\|_2^2/(F_t)_0^2\le C$
for finite $p$. Consequently $Dv\ge c D e_0$ entrywise.

The identity $D J=U D$, where
$U=I-DD^*\operatorname{diag}(a_i)$, is useful here. The matrix
$U$ has diagonal $1-5a_i$ and entries $2a_l$ in adjacent columns
$l$. Thus $U'\ge(1-\delta/g)U\ge0$ for the corresponding $U'$.
Telescoping the powers and using $J'-J=\delta D^*\mathbf1_{[R,\infty)}D$
gives
\begin{align*}
 M_p(J'^t e_0)-M_p(J^t e_0)
 &\ge \delta\sum_{j=0}^{t-1}\sum_{i\ge R}
       (D J'^j v)_i (D J^{t-1-j}e_0)_i\\
 &\ge c b^t\exp(-Cr^2/H).
\end{align*}
Indeed all summands are nonnegative, and
$D J'^jv\ge c(1-\delta/g)^j D J^j e_0\ge c' D J^j e_0$
since $\delta=1/H$. Retain $t/3\le j\le 2t/3$ and $i\in I$,
then apply \eqref{grad} to both factors. The counts $H$ and
$\sqrt H$ cancel the factors $1/H$ and $H^{-1/2}$.

\subsection{Return to the finite graph}
For either root the infinite-tree estimate transfers to the
centered row of the finite product with counting $\ell^p$ error
$O(\rho^t e^{-c_4H})$ in the norm. Indeed truncate the first-kind
expansion of the power at degree $\lfloor H/4\rfloor$ as in
Lemma~\ref{lem:compare}. The infinite product here means the
infinite tree times the same two-state walk. Its operator norm
is at most $\rho$ by the same tree energy argument for finitely
supported functions. The polynomial rows agree, and the finite
constant projection costs at most
$n^{-1/2}\exp((H/4)\operatorname{arcosh}(1/\rho))$ after scaling.
The infinite row norm is exactly the radial norm times the same
two-state row norm, between $1/2$ and one. Taking $c_0$ small
ensures $\rho^te^{-c_4H}=o(b^t\exp(-Cr^2/H))$ uniformly.
Multiplication by $n^\alpha$ completes the proof of
Theorem~\ref{thm:lower}.\hfill$\square$
\section{Slack, exceptional modes and continuous time}\label{sec:extensions}

\paragraph{Almost Ramanujan graphs.}
For simple walk on a connected $(q+1)$-regular graph let
$\rho_0=2\sqrt q/(q+1)$ and assume
$\rho=\rho_0+\Delta$ bounds the absolute nontrivial spectrum,
$\Delta\ge0$, $\Delta=o(1)$. Then \eqref{eq:check} holds at every
root with $s=\log L+L\Delta$ and radius $\lceil\sqrt L\rceil$.
To see this directly, pull the root back to the regular tree and
kill outside this radius. The radial symmetric matrix has
off-diagonals $\rho_0/2$ except for the larger first one.
Thus its even power at the origin dominates that for the path
with all off-diagonals $\rho_0/2$. At an even integer $j$ nearest
$L$ the latter is at least $c\rho_0^j L^{-3/2}$, by the top sine
eigenvector on that path, whose first squared coordinate is
of order $L^{-3/2}$. Each such walk projects into the given ball,
and distinct lifted paths have distinct projections by unique
path lifting. The diagonal spectral measure on the ball has norm
bound $\rho+O(e^{-cL})$. Powers from $|\lambda|<\rho-C s/L$
cannot account for half the lower bound for large $C$.
Moreover, the positive half of the spectrum must supply mass
at least $e^{-C's}$ near the top. Indeed apply the same argument
to the nonnegative diagonal moment of order $j+1$: the total
negative absolute moment cannot exceed the positive moment.
The small $|\lambda|$ part is negligible, and on
$|\lambda|\ge\rho-C s/L$ the two consecutive absolute powers
are comparable. This verifies the local test without input of
any long return from the finite graph.

Theorem~\ref{thm:local} now gives bounded time error in radius
\[
 O_q\big(\sqrt{L\log L}+L\sqrt{\Delta}\big)
\]
for $p\ge2$, and a geometric profile with rate $\rho$ at shifts
$o(L/(\log L+L\Delta))$ on each parity.
The proof also applies to a weighted cover with a corresponding
lower estimate on its universal tree. In particular, a fixed
growth of the slack on the scale $(\log L)/L$ need not enlarge the
order of the radius. This is a sufficient bound for regular graphs.

\paragraph{Exceptional modes.}
Here is the error accounting when an additional orthogonal
spectral projection $J$ must be removed to get the bound $\rho$.
Assume $J E=0$ and write $Q$ for the degree-$R$ truncation of
$z^t$ from Lemma~\ref{lem:compare}. The predictor
$N^\alpha\rho^t |Q(A/\rho)e_x|_{p,x}$ has absolute error at most
\begin{align*}
 & C N^\alpha\rho^t\left(2e^{-R^2/(2t)}+
 e^{R\operatorname{arcosh}(1/\rho)}
          (N^{-1/2}+\|Je_x\|_2)\right)
 +N^\alpha |A^t Je_x|_{p,x}.
\end{align*}
This follows by orthogonal splitting and the triangle inequality.
The last term is essential. For example, if one is promised at
most $k$ exceptional orthonormal eigenvectors of modulus at most
$\gamma<1$, each with $|\phi(y)|\le K\sqrt{\pi(y)}$, then
$\|Je_x\|_2\le K\sqrt{k\pi(x)}$ and the final term is at most
$kK^2\gamma^t$. These are class bounds, with no need to supply
the values of any eigenvector. Section~\ref{sec:weighted-lifts}
uses the fibre structure to handle precisely this situation.

\paragraph{Continuous time.}
Use the semigroup $e^{t(P-I)}$, full stationary reference, $N=1/\pi(x)$
and only an upper bound $\lambda_2(A)\le\rho$ off constants.
Assume the same local test \eqref{eq:check} and volume conditions.
At $t\asymp L$, $p\ge2$, the predictor
\[
 N^\alpha |e^{t(B-I)} e_x|_{p,x}
\]
satisfies \eqref{precision}, and \eqref{range} holds with $\rho^t$
replaced by $e^{-(1-\rho)t}$. Also, uniformly for $t,t+h$ in
the prescribed interval,
\[
 \log\frac{D_p(x,t+h)}{D_p(x,t)}
 =-(1-\rho)h+O(|h|s/L+e^{-cL}).
\]
Thus for $s=o(L)$ and relative precision $o(1)$ in this interval,
the predicted time has error $o(1)$ at fixed levels.

Indeed use the affine interval $[-1,\rho']$ with midpoint
$z_0=(\rho'-1)/2$ and half-width $a=(1+\rho')/2$,
where $\rho'=\rho+\pi(B_R(x))$. On writing $z=z_0+a u$,
the scaled function $e^{t(z-\rho')}$ is
$\mathbb E T_{|S_J|}(u)$ for $J$ independent Poisson of mean
$at$. Its tail beyond degree $R\le c_1 L$ costs
$O(e^{-cR^2/t})$ by the moment generating function
$\exp(at(\cosh v-1))$. The short projection is exponentially small
as before. The local eigenvalue test gives the lower bound
directly on the diagonal by positivity of the spectral multiplier
and inclusion of paths in the exponential series. To compare times,
use radius $\lfloor c_1 L\rfloor$ and
Corollary~\ref{cor:heat-cont} on $B-\rho'I$, as in the discrete
proof. The log of the normalized norm has size $O(s)$ and changes
by $O(|h|s/L)$, as asserted.
\section{When a diffusive ball suffices in \(L^2\)}
\label{sec:radiuspositive}
A diagonal positivity condition removes a logarithm from polynomial
approximation. Only the even Chebyshev polynomials of the second kind
enter the condition. In particular, positivity of their entire rows is
unnecessary.

Let \(P\) be a finite reversible Markov kernel, \(A\) its symmetric
conjugate \(A_{ij}=\sqrt{\pi_i/\pi_j}\,P_{ij}\),
and \(E\) the orthogonal projection for the eigenvalues of modulus one.
Assume irreducibility. Put \(w=\|E e_x\|_2^2\), \(L=\log(1/w)\).
Here \(w=\pi(x)\) in period one and \(w=2\pi(x)\) in period two.
With the stationary law conditioned on the accessible class,
\[
 D_2(x,t)^2=w^{-1}\|(I-E)A^t e_x\|_2^2 .
\]
Indeed \(A^t E e_x\) represents the reference law, and each periodic
class has mass \(1/2\) in period two.

\begin{theorem}\label{thm:radiuspositive}
Fix \(0<\rho<1\), \(K\ge0\), \(\eta>0\). Assume
\[
 \|A(I-E)\|\le \rho(1+K/L),\qquad
 b_j=\langle e_x,U_{2j}(A/\rho)e_x\rangle\ge0
 \quad(0\le j\le \eta L).
\]
Set \(W_r=\sum_{0\le j\le r}(j+1)b_j\). For \(t\asymp L\), uniformly
as \(L\to\infty\),
\begin{equation}\label{eq:radiuspositive}
 w\rho^{-2t}D_2(x,t)^2\asymp t^{-3/2}W_{\lfloor\sqrt t\rfloor}.
\end{equation}
There are constants \(a,c,C>0\), depending only on the fixed parameters
and the bounds on \(t/L\), such that for
\(\sqrt t\le R\le aL\) the local sum
\[
 Q_{t,R}=\sum_{j=0}^R
 \frac{2j+1}{t+j+1}4^{-t}\binom{2t}{t-j}\,b_j
\]
has error at most \(C e^{-cR^2/t}w\rho^{-2t}D_2(x,t)^2\).
We set the binomial coefficient to zero when \(j>t\).
For \(1\le R\le\sqrt t\) the quantity on the left of
\eqref{eq:radiuspositive} is between
\(c t^{-3/2}W_R\) and \(C R^{-3}W_R\).
\end{theorem}

Each \(b_j\) uses only the return probabilities through time \(2j\).
Every contributing closed path stays in the ball of radius \(j\).
For simple walk on a \((q+1)\)-regular graph take
\(\rho=2\sqrt q/(q+1)\). If \(M_j\) counts paths without immediate
reversal, then
\[
 U_j(A/\rho)=q^{-j/2}\sum_{i=0}^{\lfloor j/2\rfloor}M_{j-2i}.
\]
This follows from \(M_0=I\), \(M_1=(q+1)A\),
\(M_2=M_1^2-(q+1)I\), and \(M_{j+1}=M_1 M_j-qM_{j-1}\) for \(j\ge2\).
Thus the sign hypothesis is automatic, including for the stated
spectral slack above the Ramanujan bound.

\begin{proof}
Write \(U_j\) for evaluation at \(A/\rho\) and
\(H_s=U_{s-1}^2=\sum_{i=0}^{s-1}U_{2i}\), for integer \(s\ge1\).
The identity \(U_i U_j=\sum_{h=0}^{\min(i,j)} U_{i+j-2h}\)
follows by summing sines and extends polynomially. The coefficient of
\(U_{2l}\) in \(H_s^2\) counts \(0\le i,j<s\) with
\(|i-j|\le l\le i+j\). This is at most \(2s(l+1)\), and at least
\(c_0 s(l+1)\) for \(l\le s/2\), by taking
\(s/2\le i,j<s\) with \(|i-j|\le l\) (or directly for \(s=1\)).
Consequently, provided \(2s-2\le\eta L\),
\[
 c_0s W_{\lfloor s/2\rfloor}
 \le\|H_s e_x\|_2^2\le 2s W_{2s-2}.
\]
For \(|z|\le1+K/L\),
\[
 |H_{ks}(z)|\le k^2 \exp(2ks\sqrt{2K/L})|H_s(z)|.
\]
On the interval this uses \(|\sin(ku)|\le k|\sin u|\).
Outside, use \(\sinh(ku)/\sinh u\le k e^{ku}\)
and \(\operatorname{arcosh}(1+K/L)\le\sqrt{2K/L}\).
The possible trivial eigenvalues contribute at most
\(C_\rho w\exp(4ks\operatorname{arcosh}(1/\rho))\) to
\(\|H_{ks}e_x\|_2^2\).

Take \(1\le r\le S\le aL\), \(s=\max(1,\lfloor r/2\rfloor)\)
and \(k=\lceil 2S/s\rceil\). Then \(2s-2\le r\) and \(ks\le3S\).
Choose \(a\) so small that \(6a<\eta\) and
\(12a\operatorname{arcosh}(1/\rho)<1/2\).
Since \(b_0=1\), comparison of the last bounds gives
\begin{equation}\label{eq:radiusgrowth}
 W_S\le C (S/r)^3 \exp(C S/\sqrt L)\,W_r .
\end{equation}

Expanding \(z^{2t}\) in \(U_{2j}(z)\) gives precisely the coefficients
in \(Q_{t,R}\), by multiplying the cosine expansion by \(\sin\theta\)
and subtracting successive binomial coefficients. They are
\(\ll t^{-3/2}(j+1)e^{-c j^2/t}\) and
\(\gg t^{-3/2}(j+1)\) for \(j\le\sqrt t\), by Stirling's formula
or the ratio of successive binomial probabilities.
At the cutoff \(S_0=\lfloor aL\rfloor\) the contribution from
\(E\) to the retained sum is \(O(e^{-L/2})\).
On the complementary spectrum
\(\|U_{2j}(I-E)\|\le (2j+1)e^{2j\sqrt{2K/L}}\), so all terms
past \(S_0\) cost \(O(e^{-c_1L})\) for some \(c_1>0\).
Put \(u=\lfloor\sqrt t\rfloor\). For each block
\(mu<j\le\min((m+1)u,S_0)\), \(m\ge1\), the retained contribution is
nonnegative and at most
\[
 C t^{-3/2} W_u (m+1)^3 e^{-c_2m^2+C_2m}
\]
by \eqref{eq:radiusgrowth}. The initial block through \(u\)
contributes \(\asymp t^{-3/2}W_u\).
Summing the Gaussian tails proves the relative error estimate
after decreasing \(c\) to absorb the exponentially small remainder.
The last assertion follows from \eqref{eq:radiusgrowth} at \(S=u\).
\end{proof}

In particular, with \(m\) a nearest integer to \(L/(2\log(1/\rho))\),
\[
 t_{2,x}(\varepsilon)=m+
 \frac{\log(m^{-3/2}W_{\lfloor\sqrt m\rfloor})}
 {2\log(1/\rho)}+O_\varepsilon(1).
\]
The constants may also depend on the fixed class parameters.
Indeed \(1\le W_{\lfloor\sqrt m\rfloor}\ll m^{3/2}\)
by \eqref{eq:radiusgrowth} and \(b_1=O_\rho(1)\).
Over \(O(\log m)\) steps about \(m\) the weights at the two radii
are within constant factors by the same inequality, so monotonicity
brackets the claimed transition.
For two roots with the same local data and \(w\), agreement through
\(1\le R\le\sqrt m\) bounds the difference of their mixing times by
\[
 \frac{3}{2\log(1/\rho)}\log\frac{\sqrt m}{R}+O_\varepsilon(1).
\]
The proof also yields
\(D_2(x,t+h)/D_2(x,t)=(1+o(1))\rho^h\) uniformly for
\(|h|=O(\log t)\). Truncate at \(R=\lceil\sqrt{t\log t}\rceil\)
for both times. For one increment in \(t\) the coefficient ratio at
\(j\le R\) is
\((2t+1)(2t+2)/(4(t+1-j)(t+2+j))=1+O((\log t)/t)\).
Positivity permits this comparison term by term.
\section{A sharper radius from a local comparison across scales}
\label{sec:filter}

The loss $s$ in Theorem~\ref{thm:local} can be as large as
$O(\log L)$ simply because a normalized row has small Euclidean
norm. In that case truncating each part of the evolution with
the same absolute error wastes information. We give a local test
which often removes this loss entirely at $p=2$, and partly removes it
on either side of two. The notation and volume assumptions are those
of Section~\ref{sec:local}.

Let $M$ be the largest power of two at most $\sqrt L$. For dyadic
$1\le m\le M$ compute
\[
 G_m(z)=m^{-3}\sum_{j=m}^{2m-1}U_{j-1}(z)^2,\qquad
 V_m=\|G_m(A/\rho)e_x\|_2^2,\qquad
 U_j(\cos u)=\frac{\sin((j+1)u)}{\sin u}.
\]
In particular $V_1=1$. The test uses radius at most $4M$.
For fixed $C$ and $0\le D<4$ require
\begin{equation}\label{eq:test}
 V_m\le C(M/m)^D V_M\qquad (1\le m\le M,\ m\text{ dyadic}).
\end{equation}
No comparison at radii larger than $4M$ is required.

\begin{theorem}\label{thm:filter}
Suppose \eqref{eq:test} holds and $t\asymp L$. Write
$F=\sqrt L\,|1/2-1/p|$.
For $2\le p\le\infty$,
\begin{equation}\label{eq:filter-norm}
 c(1+F)^{-D/2}\sqrt{V_M}
 \le \frac{D_p(x,t)}{N^\alpha\rho^t}\le C'\sqrt{V_M}.
\end{equation}
For relative error at most $\xi$, $0<\xi\le 1/2$, a sufficient
radius for estimating $D_p(x,t)$ is a constant times
\begin{equation}\label{eq:filter-radii}
 \begin{cases}
 \sqrt{L\{\log(2+F)+\log(1/\xi)\}},&2\le p\le\infty,\\
 \sqrt L\,F+\sqrt{L\log(1/\xi)},&1\le p\le2 .
 \end{cases}
\end{equation}
For $p\ge2$ the profile satisfies \eqref{ratio} with $s=1+\log L$.
For $p\ge2$ the same radius at fixed precision gives the mixing time to bounded
error. If two starts share data to radius $1\le R\le 4M$, with
the same $N,d,\rho$, the ambiguity in their mixing times for
$p\ge2$ is at most
\begin{equation}\label{eq:ambiguity}
 \frac{D}{2\log(1/\rho)}
 \left\{\log_+\frac{\sqrt L}{R}+\log(1+F)\right\}+O_\epsilon(1),
 \qquad \log_+ u=\max(0,\log u).
\end{equation}
\end{theorem}

\begin{proof}
In this proof write $Z=A/\rho$, $f=(I-E)e_x$ and use the spectral
measure of $Z$ at $f$ only for estimates. On $[-1,1]$ put
$u=\arccos|z|$. Then
\begin{equation}\label{eq:jack}
 G_m(z)\asymp (1+m^2u^2)^{-1}.
\end{equation}
For $mu$ small use the small-angle sine bounds. For $mu$ large
sum $\sin^2(ju)$ by a geometric series to obtain $m/2+O(1/\sin u)$.
On the remaining compact range of $mu$ use the uniformly convergent
Riemann sums for $\int_1^2\sin^2(vmu)\,dv>0$ as $m\to\infty$.
Finitely many cases follow by continuity and consecutive indices.
The trivial contribution to each $V_m$ is $O(e^{-cL})$.

There is mass at least $c V_M$ at $u\le K/M$ for some fixed $K$.
Indeed on $u>K/M$, with $K$ dyadic, \eqref{eq:jack} bounds
$G_M^2$ by $O(K^{-4})G_{M/K}^2$, and $D<4$.
Choose $K$ large, using $V_M\gg M^{-D}$ to discard trivial modes.
It follows by integration that
\begin{equation}\label{eq:dyadic}
 \|Z^t f\|_2\asymp\sqrt{V_M},\qquad
 \|Z^j f\|_2\le C(t/(1+j))^{D/4}\sqrt{V_M}\quad(0\le j\le t).
\end{equation}
For the upper bound use $|z|^j\le C G_m(z)$ on the interval for
$m$ dyadic comparable to $\min(\sqrt{1+j},M)$.
The lower bound also gives even centered diagonal entries
$\langle e_x,Z^t f\rangle\gg V_M$ at even times, so
the proof of \eqref{ratio} applies verbatim with $s=1+\log L$,
using contraction from the next even time at odd times.

For the lower bound in \eqref{eq:filter-norm} take even $t$
and test against $G_m(Z)e_x$ with $m$ dyadic comparable to
$M/(1+F)$. The pairing is at least $cV_M$ by the edge mass
and positivity of the integrand. The test is supported in radius
$4m$. Hence its dual norm is at most
$\mu(B_{4m})^{1/2-1/p}\sqrt{V_m}\ll\sqrt{V_m}$ by H\"older.
Use \eqref{eq:test}. For odd $t$ use contraction again.
The upper estimate follows from \eqref{eq:dyadic}.
For $p\le2$ the normalized distance is at least
$c\sqrt{V_M}$ by $\mu\ge c_*$.

\paragraph{The predictor.}
For a budget $R$ between $\sqrt t$ and $c_1L$,
write $t_i=\lfloor t/2^i\rfloor$ and $j_i=t_i-t_{i+1}$
until $t_i=0$. Approximate $z^{j_i}$ by its fair-sign
Chebyshev expansion cut at
$r_i=\lfloor(1-2^{-1/4})R\,2^{-i/4}\rfloor$.
Let $Q_R$ be the product of the resulting polynomials.
Its degree is at most $R$ and each factor has norm at most
one on $[-1,1]$. Replace the factors in increasing $i$.
At replacement $i$ the remaining exact power has exponent
$t_{i+1}$. Thus by the fair-sign tail and \eqref{eq:dyadic},
\begin{align*}
 \|Z^t f-Q_R(Z) f\|_2
 &\le C\sqrt{V_M}\sum_{i\ge0}
 2^{iD/4}\exp(-c2^{i/2}R^2/t)\\
 &\le C'\sqrt{V_M}\exp(-c'R^2/t).
\end{align*}
Here $j_i\le 2t\,2^{-i}$ on nonempty blocks and the first
omitted degree exceeds the unrounded cutoff. Replacing $f$ by
$e_x$ in the polynomial costs at most
$N^{-1/2}e^{R\operatorname{arcosh}(1/\rho)}$.
This proves the first radius using
$N^\alpha\rho^t|Q_R(Z)e_x|_{p,x}$ and \eqref{eq:filter-norm}.

For $p<2$, compare successive polynomial columns at radii
$R,2R,4R,\ldots$ stopping at the last radius at most $c_1 L$.
The difference at $r,2r$ has $|\cdot|_{p,x}$ norm at most
\[
 C\sqrt{V_M}\exp\{C(1/p-1/2)r-cr^2/t\}
\]
by its support and the Euclidean estimate. The final error to
$Z^t f$ uses the total mass $dN$ and is exponentially small in
$L$ for $1/p-1/2$ sufficiently small. Summing proves the second
radius. In either range, when the proposed radius exceeds
a small constant times $L$, use the exact row at cost $t=O(L)$,
including reference mass off its support.

Finally choose the largest dyadic $m\le M$ with $4m\le R$,
or $m=1$ for $R<4$. Its $V_m$ is shared.
By \eqref{eq:jack} and \eqref{eq:test},
$c(m/M)^D V_m\le V_M\le C V_m$. Thus \eqref{eq:filter-norm}
locates both times within an interval of the claimed length,
by taking logs and bracketing. The profile gives the assertion
for an estimated crossing as in Section~\ref{sec:local}.
\end{proof}

\paragraph{Why the test works on regular Ramanujan graphs.}
With the notation of Theorem~\ref{thm:radiuspositive},
\begin{equation}\label{eq:connection}
 V_m\asymp m^{-3} W_m .
\end{equation}
Here take the exact bound $\rho$ and nonnegative diagonal entries
as in that theorem. On $[-1,1]$, $G_m^2$ is comparable to
$m^{-5}\sum_{j=m}^{2m-1} U_{j-1}^4$. One direction follows from
Cauchy--Schwarz, the other from
$|U_{j-1}|^2\le C m^2/(1+m^2 u^2)$ and \eqref{eq:jack}.
The trivial contributions are exponentially small.
The coefficient bounds on $H_j^2$ in that theorem sandwich the
last average on the diagonal between constant multiples of
$m^{-3} W_{\lfloor m/2\rfloor}$ and $m^{-3}W_{4m}$.
Apply \eqref{eq:radiusgrowth}, handling $m=1$ directly.
Thus \eqref{eq:test} holds with $D=3$ by monotonicity of $W_m$.
In particular \eqref{eq:filter-radii} interpolates between
$\sqrt L$ at two and $\sqrt{L\log L}$ at every fixed $p>2$.
\section{A lower bound on one simple regular expander}
\label{sec:radexp}

For a walk on a regular graph write
\(D_p(x,t)=n^{1-1/p}\|P^t(x,\cdot)-\pi\|_{\ell^p}\)
with counting norm and uniform \(\pi\).
Fix \(d=32\), \(\lambda=28\), \(\rho=\lambda/d=7/8\).
The examples below are simple graphs. Horizontal edges inside each
layer make it possible to tune the radial transition probabilities
while keeping every edge weight equal.

\begin{theorem}\label{thm:radexp}
Let \(T\) tend to infinity through the integers and choose
\(2<p=p_T\le\infty\). Put
\[
 \alpha=1-1/p,\qquad B=(1/2-1/p)^{-1},\qquad F=\sqrt T/B.
\]
Suppose \(F\to\infty\). There exist connected nonbipartite simple
\(32\)-regular graphs of orders \(n=n_T\), with \(\log n\asymp T\),
whose nonconstant walk eigenvalues have modulus at most \(7/8\).
Two vertices \(x,z\) of the \emph{same graph} have isomorphic rooted
balls through radius \(c\sqrt{T\log F}\), yet for every fixed
\(\varepsilon>0\), eventually
\[
 t_{p,x}(\varepsilon)-t_{p,z}(\varepsilon)\ge c'\log F .
\]
Here \(c,c'>0\) are absolute. Each start has, for every fixed \(C\)
and \(1\le s\le CT\), a set of fixed cardinality containing probability
at least \(c_C \rho^s s^{-3/2}\). For even \(s\) the same estimate holds
at the start itself. The nonconstant spectral radius is at least
\(\rho-O(1/(T\log T))\).
\end{theorem}

Thus for each fixed \(p>2\), even revealing the entire spectrum leaves
an ambiguity of order at least \(\log\log n\) at a small fixed multiple of \(\sqrt{\log n\,\log\log n}\). The spectral bound in
this example is larger than the Ramanujan bound.

\begin{proof}
\textbf{The graph.}
Use a fixed large multiple \(b\) of four. A piece of length parameter
\(r\) has layers \(0,\ldots,2r\). From the left endpoint of size \(b\)
the sizes increase by factors of nine to \(b9^r\) at the middle layer.
From the right endpoint of size \(3b/2\) the first factor is six,
followed by factors of nine, reaching the same middle layer.
Each vertex has the indicated number of children towards the middle,
each child having one parent on that side. A middle vertex has one
parent from each side. Starting at the middle, add \(H\) further layers
in a third direction, ten children per vertex and one parent per child.

Take two such pieces of parameters
\[
 D=\lfloor \gamma\sqrt{T\log F}\rfloor,\qquad
 E=\lceil K\sqrt{T\log T}\rceil,
\]
where \(\gamma>0\) will be small and \(K\) large.
Use the same \(H\) for both, merging their two final layers into a
single layer. Complete every layer with a simple regular graph so the
total degree is \(32\) everywhere. The horizontal degrees are \(23\)
at left endpoints, \(26\) at right endpoints, \(22\) on ordinary arm
layers, \(20\) at the two middles, \(21\) along the third directions
and \(31\) on the merged layer. Choose the horizontal graphs with
nonconstant eigenvalues of modulus at most \(12\).
This is possible for every sufficiently large even size by the random
regular graph theorem of Friedman (for example, the simple uniform
model in \cite[Theorem~1.1]{radfp} suffices).
Use identical labelled choices on the two initial left arms up to
layer \(D-1\), and corresponding roots \(x,z\) in layer zero of
the short and long pieces. The induced rooted balls of radius \(D-1\)
are identical. Every vertex can reach the connected final layer.

\par\medskip\noindent\textbf{The spectral bound.}
On an edge from parent \(u\) to child \(v\), use
\(2|f(u)f(v)|\le f(u)^2/k+k f(v)^2\), with \(k=3\) on the arms
and \(k=5\) on the third directions.
Adding the horizontal degrees gives the following bounds at each
vertex for the absolute quadratic form, as coefficients of \(f^2\):
\[
 \begin{gathered}
 23+9/3=26,\quad 26+6/3=28,\quad 22+3+9/3=28,\\
 20+2\cdot3+10/5=28,\quad 21+5+10/5=28 .
 \end{gathered}
\]
On the final layer require the sum of \(f\) there to be zero. Its
coefficient is then at most \(12+5=17\). This single linear constraint
bounds the second eigenvalue by \(28\) via the min--max principle.
For the lower edge of the spectrum, the horizontal form on the final
layer is bounded below by \(-12\|f\|_2^2\) there without any constraint.
Thus every eigenvalue is at least \(-28\), excluding bipartiteness.
Conversely the two separated arm interiors of the long piece each
admit a trial vector with Rayleigh quotient
\(22+6\cos(\pi/E)\). Use a sine wave on layers \(1,\ldots,E-1\)
of the corresponding arm in the orthonormal basis of normalized layer
indicators. The supports have no edge between them, so min--max
gives the asserted lower bound on the nonconstant spectral radius.

\par\medskip\noindent\textbf{A local lower estimate at both roots.}
Keep only trajectories in layers \(0,\ldots,D-1\) on a left arm.
In the basis of normalized layer indicators the adjacency has
off-diagonal \(3\) and diagonal at least \(22\). These layer counts
apply from any starting vertex of a layer because all interlayer
degrees are constant there. For the matrix with diagonal exactly \(22\),
the entry at \(0,0\) of its \(s\)-th power divided by \(\lambda^s\) is
\[
 \frac{2}{D+1}\sum_{j=1}^D
 \sin^2\!\left(\frac{\pi j}{D+1}\right)
 \left(\frac{22+6\cos(\pi j/(D+1))}{28}\right)^s
 \gg s^{-3/2}.
\]
Indeed \(D/\sqrt s\to\infty\) uniformly for \(1\le s\le CT\),
and one can sum the terms \(j\le(D+1)/(2\sqrt s)\).
This proves the lower bound on the starting layer.
For even \(s\), the same bound divided by \(b\) holds on the
diagonal at either root. The norm squared of the killed half-time
row dominates its projection onto layer constants, and this
projection evolves by the layer matrix from \(b^{-1/2}e_0\).

\par\medskip\noindent\textbf{The remote root.}
Consider the infinite graph obtained by continuing the initial left
arm of \(z\) indefinitely with nine children, using the same horizontal
choices through layer \(E-1\). Its adjacency \(A_\infty\) has norm at
most \(28\) by the edge estimate. The orthogonal complement of the
layer constants has norm at most \(12+6=18\) since parent and child
degrees are constant between adjacent layers. On layer constants
the matrix \(J\) has off-diagonal \(3\), diagonal \(22\) except for
\(23\) at zero. The estimate
\begin{equation}\label{eq:radhalf}
 0\le (J^s)_{0j}\le C\lambda^s(j+1)s^{-3/2}
\end{equation}
can be seen directly. Set \(a=1/3\),
\(h_j(\theta)=U_j(\cos\theta)-aU_{j-1}(\cos\theta)\), \(U_{-1}=0\).
Then
\[
 (J^s)_{0j}=\frac2\pi\int_0^\pi
 (22+6\cos\theta)^s h_j(\theta)
 \frac{\sin^2\theta}{1-2a\cos\theta+a^2}\,d\theta .
\]
For \(s=0\) integrate cosines using
\(\pi^{-1}\int_0^\pi \cos(k\theta)/(1-2a\cos\theta+a^2)\,d\theta
=a^k/(1-a^2)\) for \(k\ge0\), from the geometric series.
The recurrence for \(h_j\) then proves the formula by induction,
including \(23h_0+3h_1=(22+6\cos\theta)h_0\).
Now \(|h_j|\le2(j+1)\) and the normalized multiplier is bounded
by \(e^{-c\theta^2}\), giving \eqref{eq:radhalf}.
In counting \(\ell^p\), the normalized indicator of layer \(j\)
has norm \((b9^j)^{-1/B}\). Thus
\[
 \|\lambda^{-s} A_\infty^s e_z\|_{\ell^p}
 \le C s^{-3/2} B^{1+1/p}
\]
by summing over disjoint layers, using
\((j+1)9^{-j/B}\le C B e^{-c j/B}\).
This includes \(p=\infty\).

For \(T/2\le s\le C_0T\) and \(\log n\asymp T\) we obtain
\begin{equation}\label{eq:radupper}
 D_p(z,s)\le C n^\alpha\rho^s T^{-3/2} B^{1+1/p}.
\end{equation}
Here \(C_0\) will be an absolute constant. Indeed truncate
\(u^s=\mathbb E T_{|S_s|}(u)\) at \(|S_s|< E\), where \(S_s\) is
a simple symmetric walk on the integers and \(T_j\) is the first-kind
Chebyshev polynomial. The retained rows agree for the finite and
infinite adjacency matrices divided by \(\lambda\), under the local
identification. The two discarded parts on spectra in \([-1,1]\)
cost at most \(4e^{-E^2/(2s)}\) in total in counting \(\ell^2\).
The finite trivial component of the retained part costs at most
\(n^{-1/2}e^{E\operatorname{arcosh}(d/\lambda)}\).
Both are \(O(T^{-3})\) upon choosing \(K\) large enough in terms of
\(C_0\), and counting \(\ell^p\) is bounded by counting \(\ell^2\).

\par\medskip\noindent\textbf{Transmission through the middle.}
Work first in the short piece, with its third direction infinite.
Kill paths if they leave the piece. In the basis of normalized layer
indicators divide the adjacency by \(\lambda\). Denote this matrix
by \(M\), writing the arm indices as \(0,\ldots,m\) with \(m=2D\).
Each arm edge has unnormalized coefficient \(3\) except the last
one, of coefficient \(\sqrt6\). The branch from the middle has
off-diagonal \(\sqrt{10}\) and diagonal \(21\) away from the middle.
Let \(M_0\) be the path matrix obtained by deleting this branch
and increasing the middle diagonal from \(20/\lambda\) to
\(22/\lambda\).

The missing diagonal weight \(2/\lambda\) is exactly the total
weight of excursions from the middle into the infinite branch
until first return. In fact for the half-line matrix \(J_b\) with
diagonal \(21\) and off-diagonal \(\sqrt{10}\),
\[
 G=((28I-J_b)^{-1})_{11}=\frac1{7-10G}=\frac15,\qquad
 \sum_{\ell\ge0}\frac{10}{\lambda^2}(J_b/\lambda)^\ell_{11}
 =\frac{10G}{\lambda}=\frac{2}{\lambda}.
\]
The resolvent identity follows by eliminating the first coordinate.
Finite truncations iterate \(u\mapsto(7-10u)^{-1}\) from zero,
selecting the smaller root. The excursion length has an exponential
tail after normalization since \(21+2\sqrt{10}<28\).

Consequently each \(M_0\)-path has a distribution of realizations as
\(M\)-paths of the same total weight. Split each middle hold into
weights \(20/\lambda\) and \(2/\lambda\), replacing the second by a
random excursion proportional to its weight. This decomposition is
unique after collapsing excursions. For paths of length at most
\(4T\), the expected realized length is \(O(T)\). With probability
at least \(1/2\) the length is at most \(C_0T\) and each excursion
has length at most \(C_1\log T\), by Markov's inequality and a union
bound for absolute \(C_0,C_1\). Thus the same lower estimates on
sums of weights, up to a factor of two, hold in the finite piece
before visiting the merged layer whenever \(H>C_1\log T\).

\par\medskip\noindent\textbf{A path estimate.}
With \(h_i=1\) for \(0\le i<m\) and \(h_m=\sqrt{3/2}\),
\(Q_{ij}=(M_0)_{ij}h_j/h_i\) is a substochastic walk on the path.
In the interior it steps either way with probability \(3/28\)
and otherwise holds. At \(m\) it steps left with probability \(2/28\)
and otherwise holds. At zero it is killed with probability \(2/28\)
and steps right with probability \(3/28\). The reversible weights
are \(h_i^2\).

From zero it hits \(m\) alive by time \(T\) with probability at least
\[
 c T^{-1/2}e^{-C m^2/T}.
\]
Indeed use the free lazy walk \(Y\) with the interior probabilities
and count the event \(\min_{i\le T}Y_i\ge0,\ Y_T\ge m\), starting
at zero. Up to the first hit each admissible prefix has at least
the same weight for \(Q\). Reflection at \(-1\) gives probability
\(\Pr(Y_T=m)+\Pr(Y_T=m+1)\). Conditional on the binomial number of
moves being within \(2\sqrt T\) of its mean, an event of probability
bounded below, one of the two positions has the appropriate parity.
Stirling's formula gives the claimed bound since \(m=o(T)\).

Starting at \(j\) with \(m-\lfloor B\rfloor\le j\le m\), the
probability of hitting \(m\) alive by time \(T\) is bounded below
by a constant. The free walk reaches the required displacement
with probability bounded below by the central limit theorem, since
\(B=o(\sqrt T)\). Its probability of first reaching zero is
\(O(T/m^2)=o(1)\) by the maximal inequality.
Moreover
\[
 (M_0^{2k})_{mm}=Q^{2k}_{mm}\gg T^{-1/2}\qquad(T/2\le k\le T).
\]
Stop the path from \(m\) on first reaching zero. Its mean squared
distance from \(m\) is at most \(k\) after \(k\) steps by conditional
expectation. Thus the stopping probability is \(O(T/m^2)\) and at
least half the unstopped mass is within \(3\sqrt T\) of \(m\).
Cauchy--Schwarz on those positions and reversibility give the bound.

Concatenate the first-passage path from zero, a return of even length
in \([T,2T]\), and the reverse of a first-passage path from \(j\)
to \(m\). In \(M_0\)-weights reversal is exact, and the changes
between \(Q\)-weights and \(M_0\)-weights cost bounded factors at
the endpoints. The first and last visits to \(m\) identify both cuts.
Summing and using the excursion replacement yields, for the finite
normalized layer matrix killed on reaching the merged layer,
denoted by \(M_H\),
\[
 \sum_{s=T}^{\lfloor C_0T\rfloor}
 \sum_{j=m-\lfloor B\rfloor}^m (M_H^s)_{0j}
 \ge c B e^{-C m^2/T}.
\]
In particular some \(t\in[T,C_0T]\), chosen using only paths with
excursions of length at most \(C_1\log T\), works simultaneously
for all \(H>C_1\log T\) with the time sum replaced by the single
term and its right side divided by \(C_0T\).

\par\medskip\noindent\textbf{Choice of order.}
If the \(j\)-th layer has size \(N_j\), the uncentered probability
from \(x\) reaching that layer at time \(t\) is at least
\(\rho^t\sqrt{N_j/b}\,(M_H^t)_{0j}\) by counting paths avoiding the
merged layer. The counting norm on this layer is at least that
probability times \(N_j^{1/p-1}\). Over the selected layers
\(N_j^{-1/B}\gg1\) since \(N_j\le 2b9^B\).
Applying H\"older over these layers and then centering gives
\begin{equation}\label{eq:radlower}
 D_p(x,t)\ge c n^\alpha \rho^t T^{-1} B^{1/p}
 e^{-C m^2/T}-1.
\end{equation}
Choose \(\gamma\) small enough that \(e^{-C m^2/T}\ge F^{-1/4}\),
and \(K\) large enough for \eqref{eq:radupper}. Finally choose \(H\)
so that
\[
 n^\alpha \rho^t T^{-3/2} B^{1+1/p}\asymp F^{-1/4}.
\]
This is possible because \(n\asymp b9^E10^H\), \(E=o(T)\),
\(1/2<\alpha\le1\), and increasing \(H\) by one changes order by
at most a fixed factor. In particular \(H\asymp T\), as required.
Now \eqref{eq:radlower} gives \(D_p(x,t)\ge cF^{1/2}-1\).
At \(s=t-\lfloor\log F/(8\log(1/\rho))\rfloor\),
\eqref{eq:radupper} gives \(D_p(z,s)=O(F^{-1/8})\).
Monotonicity proves the result.
\end{proof}

\par\medskip\noindent\textbf{The local comparison test on these examples.}
Both roots satisfy \eqref{eq:test} with exponent \(3\).
Indeed \(4M<D\) eventually, since here \(M\le\sqrt{\log n}\)
and \(D/\sqrt T\to\infty\). Thus each \(V_m\), \(m\le M\),
agrees exactly with its value on the infinite left arm.
On layer constants the contribution is
\[
 \frac{2}{b\pi}\int_0^\pi
 G_m\!\left(\frac{22+6\cos\theta}{28}\right)^2
 \frac{\sin^2\theta}{1-2a\cos\theta+a^2}\,d\theta
 \asymp m^{-3},\qquad a=1/3 .
\]
The formula follows by linearity from the integral proving
\eqref{eq:radhalf} with \(j=0\), since the squared projection onto
the initial layer indicator is \(1/b\).
The estimate follows from \eqref{eq:jack} and
\(\arccos((22+6\cos\theta)/28)\asymp\theta\):
integrate \(\theta^2(1+m^2\theta^2)^{-2}\) near zero.
The orthogonal complement contributes \(O(m^{-4})\) by its
spectral bound \(18/28\) after normalization.
Consequently \(V_m\asymp m^{-3}\). This shows the necessity of
the \(\log(2+F)\) term of \eqref{eq:filter-radii} as \(F\to\infty\),
including for norms approaching two.
\section{Sharpness across scales}\label{sec:sharp}

The first line of \eqref{eq:filter-radii} is sharp up to constants
for the class \eqref{eq:test} with $D=3$, for sufficiently small $\xi$ with $\log(1/\xi)\le cL$. At $p=2$ even the
coefficient of $\log(\sqrt L/R)$ in \eqref{eq:ambiguity} is sharp.
For exact Ramanujan graphs we give a smaller lower bound in
Section~\ref{sec:exactpair}.

\begin{proposition}\label{prop:sharp}
For $\rho=127/128$, large $H$ and every integer $1\le r\le\sqrt H$,
two starts $x,y$ on one symmetric bounded-degree chain as in
Theorem~\ref{thm:lower} can agree through radius $r$, pass
\eqref{eq:test} with $D=3$, and satisfy uniformly for $p\ge2$
\[
 t_{p,y}(\epsilon)-t_{p,x}(\epsilon)\ge
 \frac{3}{2\log(1/\rho)}\log(\sqrt L/r)-O_\epsilon(1).
\]
For $p=2$ equality holds up to bounded error.
\end{proposition}
\begin{proof}
Use the two-tree construction with $g=1/128$ on both trees.
Put $m_0=\max(100,r+2)$, and define $h$ as before with $H$ in
the definition of $k$ replaced by $m_0^2$, through level $m_0$.
Thus $h_{m_0}\asymp m_0^{-1/2}$. On the first tree
continue $h_i=h_{m_0}i/m_0$ for $i>m_0$, and on the second take
$h_i=h_{m_0}m_0/i$. Use the same formula for $a_i$ in terms
of each tree's own $h$. Both infinite matrices satisfy $Jh=\rho h$.
The weights agree through link $m_0-1$. For $i\ge m_0$ the ratio
$\sum_{j\le i}2^jh_j/(2^ih_i)$ starts at two and evolves by
$z\mapsto 1+(h_i/(2h_{i+1}))z$. Hence it stays between one
and three. In particular $g/4\le a_i\le 3g$ throughout.
The bare leaf Laplacian ratio is now
$a_{H-1}(1-2h_{H-1}/h_H)\ge-6g$ for large $H$.
The same leaf expander, min--max and tensor product give the
required spectral claim.

Polynomial columns through degree $4M$ agree with the corresponding
infinite examples. The tensor factor retains half the squared norm
from the constant mode and adds $O(m^{-4})$ from the other by
\eqref{eq:jack} and $\|J\|\le\rho$. Write $B_m=\sum_{i\le m}h_i^2$.
For the second tree $B_m\asymp1$ and for the first
$B_m\asymp1+(m/m_0)^3$. On either tree,
\[
 \|G_m(J/\rho)e_0\|_2^2\gg 1/B_{4m}\asymp1/B_m.
\]
Indeed its pairing with $h$ truncated at $4m$ is $G_m(1)h_0\asymp1$
by the finite recurrence. This settles the second tree by the
boundedness of the polynomial.

For the matching upper bound on the first tree use the spectral
measure of $J/\rho$ at $e_0$. Define polynomials $p_i$ by
$p_i(J/\rho)e_0=e_i$, starting at $p_0=1$ and solving the
tridiagonal recurrence. They are orthonormal in this measure.
For $l_i(z)=p_i(z)/h_i$, summing the recurrence gives
\[
 2a_i h_i h_{i+1}(l_{i+1}-l_i)
 =-\rho(1-z)\sum_{j\le i}h_j^2 l_j.
\]
For $m\ge m_0$ one has
$\sum_{i<m} B_i/(a_i h_i h_{i+1})\ll m^2$.
Indeed up to $m_0$ each summand is $O(m_0)$, and thereafter
it is $O(i)$. Thus $1/2\le l_i\le1$ through $m$ whenever
$0\le1-z\le c/m^2$, by induction from $l_0=1$.
The polynomial $\sum_{i\le m}h_i p_i$ has squared norm $B_m$
and is at least $B_m/2$ on this interval. Hence the root spectral
mass there is at most $4/B_m$. The estimate holds for smaller $m$
by increasing the constant. The spectrum is nonnegative, so
\eqref{eq:jack} and summation over dyadic annuli in $\arccos z$
give the upper bound $C/B_m$. Indeed angles up to $2^j/m$ have
mass $O(2^{3j}/B_m)$ and the squared filter is $O(2^{-4j})$
on the corresponding annulus for $j\ge1$.

Consequently $V_m\asymp 1/B_m$ on both finite examples and
\eqref{eq:test} holds. On the first tree
\eqref{eq:filter-norm} gives an upper bound
$C(m_0/\sqrt L)^{3/2}$ for the normalized distance. On the second
the diagonal estimate in the proof of \eqref{eq:dyadic} gives a
positive constant lower bound at even times, hence at all times
by contraction. Bracket the two crossings as before.
\end{proof}

\paragraph{Putting the lower bounds together.}
The examples of Theorem~\ref{thm:lower} with $s=1$ have $V_M\gg1$,
by \eqref{fast} at $p=2$ and $|z|^t\ll G_M(z)$ on the complementary
spectrum at $t\asymp L$. Thus \eqref{accuracy} forces the precision
term $\sqrt{L\log(1/\xi)}$ for sufficiently small $\xi$ with
$\log(1/\xi)\le cL$. For $F\to\infty$ the simple graphs of
Theorem~\ref{thm:radexp} force the $\sqrt{L\log(2+F)}$ term
even for bounded additive time prediction. When $F$ is bounded,
Proposition~\ref{prop:sharp} rules out any $o(\sqrt L)$ radius
for bounded error. Thus both terms of \eqref{eq:ambiguity} have the
right order where they diverge, in the worst case over classes
containing these examples.
\section{Locally identical starts on exact Ramanujan graphs}
\label{sec:exactpair}
Even within the exact Ramanujan class some growing radius is necessary.
We use the critical subgraph \(K_{2,q+1}\) from \cite{mix,simple}.
An excursion count finds tree neighbourhoods at different distances
from this subgraph. A bound on pairs of paths with the same endpoint
then gives a single estimate for all norms from two to infinity.

\begin{theorem}\label{thm:exactpair}
Fix \(q\ge2\). For arbitrarily large \(n\) there is one simple
connected bipartite \((q+1)\)-regular Ramanujan graph with the following
property. Put \(N=n/2\), \(L=\log N\) and \(\rho=2\sqrt q/(q+1)\).
For each integer \(0\le R\le\log_q(L/\log L)-C_q\) there are two
vertices \(x,z\) whose radius-\(R\) balls are trees and, uniformly
for \(2\le p\le\infty\), at each fixed \(\varepsilon>0\),
\[
 t_{p,x}(\varepsilon)-t_{p,z}(\varepsilon)\ \ge\
 \frac{\log(L/\log L)-R\log q}{2\log(1/\rho)}
 -O_{q,\varepsilon}(1).
\]
In particular \(R=\lfloor\theta\log_q L\rfloor\) is possible
for every fixed \(0<\theta<1\), with separation of order \(\log L\).
\end{theorem}

\begin{proof}
We first work on any such graph containing the indicated subgraph
\(H\). Write \(Y\) for its side of size \(q+1\), and fix \(y\in Y\).
All exits from \(H\) start in \(Y\). In this proof paths have no
immediate reversal and their weight is \(q^{-l/2}\) at length \(l\).
Put
\(S=\lceil L^{2/3}\rceil\) and \(\omega=(\log L)/L\).

\par\medskip\noindent\textbf{First returns to the subgraph.}
Let \(a\) be the total weight of paths of length at most \(4S\)
starting and ending in \(Y\), using exterior edges at both ends
and with no interior vertex in \(H\). We claim
\begin{equation}\label{eq:exc-small}
 a\ll_q \omega.
\end{equation}
To prove this, fix endpoints \(u,v\in Y\) realizing at least
\(a/(q+1)^2\) of the weight. The internal paths in \(H\) between
any specified vertices of \(Y\) have weight bounded below and above
by positive constants for every sufficiently large even length
\(2j\). In fact their total weight at this length is the corresponding
entry of \(2q^{-j}(\mathbf1\mathbf1^\top-I)^j\) on \(Y\):
the two small-side vertices alternate and consecutive large-side
vertices must differ.

Take \(J=\lfloor(\log_q n)/3\rfloor\) and \(b=\lceil\log L\rceil\).
Between \(y\) and itself concatenate \(b\) of the chosen excursions,
with \(b+1\) internal stretches before, between and after them.
Let each stretch independently have even length between
\(J/(4b+4)\) and \(J/(2b+2)\). These give distinct paths since
the excursions are recovered from visits to \(H\). There is no
reversal across a join and the total length is at most \(J\)
for large \(n\), since \(bS=o(J)\). There are at least \(cJ/b\)
admissible lengths per stretch. The total weight is therefore at
least \((c_qJ/b)^{b+1}a^b\), with \(c_q>0\) independent of \(b\).
On the other hand the total weight from \(y\) to itself through
length \(J\) is \(O_q(J^2)\). Indeed at length \(i\) it is at most
\(U_i(P/\rho)_{yy}\) by the path identity of
Theorem~\ref{thm:radiuspositive}. On the nontrivial space the
operator norm is at most \(i+1\), and the remaining contribution
is \(O_q(q^{i/2}/n)\). Thus
\(a\ll_q (b/J)(Jb)^{1/b}\ll_q\omega\), proving \eqref{eq:exc-small}.

All paths from \(Y\) back to \(Y\) of length at most \(4S\)
which use exterior edges at both ends have total weight \(O(a)\),
even with intermediate visits to \(H\). Between consecutive
first-return excursions allow an internal path, including the empty
one, of total weight \(O_q(S)\) summed over all lengths up to \(4S\).
The upper bound follows by summing \(a\sum_{j\ge0}(C_q S a)^j\).

\par\medskip\noindent\textbf{Finding the starts.}
Let \(1\le h\le \lceil3\log_q L\rceil\).
There are \(\gg_q q^h\)
simple paths \(\xi\) of length \(h\) from \(y\) avoiding \(H\)
after the start. To see this, initially allow all \((q-1)q^{h-1}\)
paths starting with an exterior edge. The fraction hitting \(H\)
is \(O_q(a)\) by counting their first-return prefixes of length
\(j\) with probability \(O_q(q^{-j})\) apiece.
If the first repeat before hitting \(H\) occurs at step \(j\),
revisiting step \(i\) with \(1\le i<j\), continue from the repeat
back along the reversed initial \(i\) edges. This gives a first-return
excursion of length \(j+i\), since the prefix up to step \(j-1\)
is simple and the repeated cycle has length at least three.
For each \(i,j\) the prefix is recovered from the excursion.
Its probability is \(O_q(q^{-j})\ll_q q^{-(i+j)/2}\), so the
excluded fraction here is \(O_q(h^2a)=o(1)\).

For a vertex \(z\) let \(B(z)\) be the total weight of nonempty
closed paths from \(z\) of length at most \(2S\).
We claim
\begin{equation}\label{eq:exc-av}
 q^{-h}\sum_\xi B(\operatorname{end}\xi)\ll_q a+h q^{-h} S^2 .
\end{equation}
For such \(\xi\) and a closed path \(\gamma\) at its endpoint,
reduce \(\xi\gamma\xi^{-1}\) by cancelling adjacent inverse edges,
obtaining \(\beta\) at \(y\). Let \(i,j\le h\) be the cancellations
at the two joins, counted in pairs. The middle path cannot be
consumed entirely: this would identify the vertices of \(\xi\)
at indices \(h-i,h-j\), so \(i=j\) by simplicity and \(\gamma\)
would itself have a reversal. In particular
\[
 q^{-h}q^{-|\gamma|/2}
   =q^{-i-j}q^{-|\beta|/2}.
\]
Given \(\beta,i,j\), its two ends prescribe the initial
\(h-\min(i,j)\) edges of \(\xi\) from one end or the other,
leaving \(O_q(q^{\min(i,j)})\) choices. The cancelled segments
then recover \(\gamma\). For \(i,j<h\) both ends of \(\beta\)
are exterior and \(|\beta|\le 4S\), so their total weight is
\(O(a)\). Sum the multiplicities with factor \(q^{-i-j}\)
using \(\sum_{i,j\ge0}q^{-\max(i,j)}<\infty\).
When \(\max(i,j)=h\), allow all closed paths at \(y\) through
length \(4S\), of total weight \(O_q(S^2)\) by the preceding
polynomial estimate. This proves \eqref{eq:exc-av}.

Take \(h=\lceil3\log_q L\rceil\). Some endpoint \(z\) has
\(B(z)\ll_q\omega\). A cycle in its induced radius-\(R\) ball
would give a nonempty closed path of length at most \(2R+1\)
without immediate reversal, by taking a nonforest edge and two
breadth-first paths. Its weight is at least \(q^{-R-1/2}\),
impossible if \(C_q\) is large enough.

For the nearer start use \(h=R+1\), and count only closed paths
\(\gamma\) of length at most \(2R+1\) in \eqref{eq:exc-av}.
Now \(i=j=h\) is impossible since \(|\gamma|<2h\).
When exactly one cancellation reaches \(h\), at least one end
of \(\beta\) is exterior. The weight of all such closed paths at
\(y\) of length at most \(4h\) is \(O_q(ha)\): reverse if needed
so the first edge is exterior, and allow a final internal stretch
of total weight \(O_q(h)\) after the last excursion. The other
stretches were already summed in the geometric bound above.
Consequently the right side for this shorter count is
\(O_q(a+h^2 q^{-h}a)=O_q(\omega)\).
Some endpoint \(x\) therefore also has a tree ball of radius \(R\).
Keep the corresponding simple path from \(y\) to \(x\).

\par\medskip\noindent\textbf{A bound for colliding paths.}
Write \(\alpha=1-1/p\). Work uniformly over a compact interval
of positive multiples \(t/L\) containing all
\(\alpha/\log(1/\rho)\) in its interior. Use the positive expansion
\(u^t=\sum_i a_{t,i}U_i(u)\), where
\[
 a_{t,i}=\frac{2(i+1)}{t+i+2}2^{-t}\binom{t}{(t-i)/2}
\]
with invalid indices zero. At \(u=P/\rho\), keeping \(i\le S\)
without centering costs \(O(e^{-c L^{1/3}})\) in counting
\(\ell^p\) norm compared with the centered power divided by \(\rho^t\).
Indeed on the nontrivial spectrum use \(|U_i|\le i+1\) and the
binomial tail. The short trivial part costs \(O_q(q^{S/2}/\sqrt n)\).
By the path identity the retained column at a start is the sum
over paths of length \(j\le S\) of the following weights, grouped
by endpoint:
\[
 d_j q^{-j/2},\qquad d_j=\sum_{l\ge0:\,j+2l\le S}q^{-l}a_{t,j+2l}
 \le C t^{-3/2}(j+1)e^{-c j^2/t}.
\]
This bound follows from the binomial estimate and geometric summation.
Put \(B=\min(\sqrt t,1+1/(p-2))\), with the endpoint conventions.

At \(z\) keep one heaviest path per occupied endpoint.
There are at most \(C_q q^j\) paths of length \(j\).
The counting norm of the kept column is therefore bounded by
\[
 C_q t^{-3/2}
 \left\|\big((j+1)e^{-c j^2/t}q^{-(1/2-1/p)j}\big)_{j\ge0}\right\|_p
 \le C'_q t^{-3/2} B^{1+1/p}.
\]
Indeed in blocks of length \(\lceil B\rceil\) the exponential factor
decays at least geometrically in the block index, by one of its
two factors. This includes the supremum case.

The squared Euclidean norm of the remaining column is bounded by
the sum of products over ordered pairs of distinct paths ending
together. At each endpoint the square of each remaining weight
is bounded by its product with the heaviest weight. Concatenate the first path
with the reverse of the second and cancel their common terminal
segment of length \(l\). This leaves a nonempty closed path of
length \(j\le2S\) at \(z\). Given it and the split position
\(0\le i\le j\), at most \(C_q q^l\) segments can be restored.
The two lengths are \(i+l,j-i+l\). The factor \(q^{-l}\)
from their weights cancels this multiplicity. Since
\(d_k\le C t^{-1} e^{-c' k^2/t}\), the coefficient of the closed
path weight \(q^{-j/2}\) is at most
\[
 C\sum_{i=0}^j\sum_{l\ge0} t^{-2}
 e^{-c'((i+l)^2+(j-i+l)^2)/t}
 \le C(j+1)t^{-3/2}e^{-c'' j^2/t}\le C/t.
\]
Hence the remainder costs at most \(C\sqrt{\omega/t}\)
in every counting \(\ell^p\) under consideration. We obtain
\[
 D_p(z,t)\ll_q N^\alpha\rho^t
       (t^{-3/2}B^{1+1/p}+t^{-1/2}\sqrt\omega).
\]

\par\medskip\noindent\textbf{Amplification at the nearer start.}
From \(x\) follow the \(h=R+1\) steps to \(y\), run inside \(H\)
from \(y\) to itself, then take an exterior path of length
\(1\le j\le 6B\) avoiding \(H\) after departure. There are
\(\gg_q q^j\) such exterior paths by the same first-hit estimate
as above, since \(6B<4S\). Use the \(j\)'s for which \(h+j\equiv t\)
modulo two. Each admits \(\gg\sqrt t\) even internal lengths in
\([\sqrt t,2\sqrt t]\), with total internal weight bounded below
at each length. At each resulting total length \(i\) the coefficient
\(a_{t,i}\gg_q t^{-1}\) by Stirling's formula.
For each fixed exterior path the contributions end together, giving
at least \(c_q t^{-1/2}q^{-(h+j)/2}\). The paths in different
groups are distinct by their last visit to \(H\). Merging endpoints
only improves the norm bound. Since
\((1/2-1/p)B=O(1)\), summing over the admissible \(j\)'s yields
\[
 D_p(x,t)\gg_q N^\alpha\rho^t t^{-1/2}q^{-h/2}B^{1/p}.
\]
The exponentially small truncation error is harmless here.
For all times in this interval we may freeze \(t\) at \(L\) in
the polynomial factors up to uniform constants. Since
\(B\le\sqrt t\) and \(L^{-1/2}\le\sqrt\omega\), the ratio of the
lower and upper prefactors is at least \(c_q q^{-h/2}/\sqrt\omega\).
Bracketing the two thresholds proves the stated inequality.
For the order upper bound in the fixed-\(\theta\) statement use
Theorem~\ref{thm:filter}, which gives ambiguity \(O(\log L)\).

\par\medskip\noindent\textbf{Existence of the graphs.}
We recall the argument of \cite{mix} to specify the input exactly.
Start with \(K_{q+1,q+1}\), marking a pair of twins. At each stage
fix positive signs on all edges incident to the twins and independent
fair signs on every other edge. In the signed adjacency change the
twin coordinates to normalized sum and difference. The latter isolates
a zero and the former has a star with weights \(\sqrt2\). Every
permutation cycle of length at least three in the determinant uses
some random sign exactly once. Thus the expected characteristic
polynomial equals
\[
 z\left(z\mu_D(z)-2\sum_{i\in Y}\mu_{D-i}(z)\right),
\]
where \(D\) deletes the twins and \(\mu\) denotes the matching
polynomial with a factor \(-1\) per edge and \(z\) per unmatched vertex.
For \(z>2\sqrt q\) these matching polynomials are positive and
\(\mu_{F-i}/\mu_F<1/\sqrt q\) whenever \(\deg_F(i)\le q\)
for any induced \(F\). Indeed the inverse ratio is
\(z-\sum_{j\sim_F i}\mu_{F-i-j}/\mu_{F-i}\), giving both assertions
by induction, since every summand has lost a neighbour.
In \(D\), each \(i\in Y\) has degree \(q-1\), so its ratio is
less than \(\sqrt q/(q+1)\) and the displayed expectation is
positive. By the signing interlacing theorem of Marcus, Spielman
and Srivastava \cite[Theorems~4.4 and 5.2]{mss-radius}, with the
fixed signs ordered first, some completion has largest eigenvalue
at most \(2\sqrt q\). Bipartiteness gives the opposite bound.
The two-sheeted lift has the old and signed spectra by splitting
into sheet sums and differences. In particular it is connected,
simple, bipartite, Ramanujan and still contains a marked twin pair.
Iteration proves existence.
\end{proof}

\section{How the required radius shrinks below two}
\label{sec:metric-tilted}

For simple walk on Ramanujan graphs the radius for bounded error in
the mixing time decreases as one moves below two. A single family of
partial sums of return polynomials works for every exponent in this
range. Recovering the distance to small relative error uses a different
radius.

Consider a connected simple $(q+1)$-regular graph, $q\ge2$ fixed.
Let $P$ be simple walk, $N=n/d$ with period $d$, and use the uniform
reference $\nu_t$ on the allowed class. Set
\[
 T=\tfrac12\log q,\quad \rho=\operatorname{sech}T,\quad L=\log N,
 \quad 1+\eta\le p\le2,
\]\[
 \alpha=1-1/p,\quad \theta=(1/p-1/2)\log q,\quad
 \lambda=\log\frac{\cosh T}{\cosh\theta}.
\]
Here $0<\eta<1$ is fixed. We allow the absolute nontrivial spectral bound
\begin{equation}\label{eq:metric-slack}
 \max_{\xi\in\operatorname{spec}(P)\setminus\{1,-1\}}|\xi|
 \le \rho\left(1+\frac K{L+\theta^2L^2}\right)
\end{equation}
with fixed $K\ge0$. In particular $K=0$ is the Ramanujan case.
Write $U_j=U_j(P/\rho)$ and
\[
 W_r=\sum_{k=0}^r(k+1)U_{2k}(x,x),\qquad
 r(t)=\left\lceil\min(\sqrt t,1/\theta)\right\rceil,\qquad
 u(t)=t\tanh\theta ,
\]
using $1/0=\infty$. The number $W_r$ uses just the ball of radius $r$.

\begin{theorem}\label{thm:metric-tilted}
Let $t_0=\alpha L/\lambda$ and $r_0=r(t_0)$.
Uniformly under \eqref{eq:metric-slack}, the first time with
$D_p(x,t)\le\epsilon$ for any fixed $\epsilon>0$ is
\begin{equation}\label{eq:metric-time}
 t_{p,x}(\epsilon)=
 \frac{\alpha L-\tfrac\alpha2\log L+
       \tfrac12\log W_{r_0}-\log r_0}{\lambda}
       +O_{q,\eta,K,\epsilon}(1).
\end{equation}
More precisely, there is $c_0>0$ such that for $|t-t_0|\le c_0 L$,
writing $r=r(t)$, we have
\begin{equation}\label{eq:metric-distance}
 D_p(x,t)\asymp N^\alpha e^{-\lambda t} t^{-\alpha/2}
                   \frac{\sqrt{W_r}}{r}.
\end{equation}
For $1\le z\le c_0\sqrt t$, put
\[
 a_{t,i}=\frac{2(i+1)}{t+i+2}\,2^{-t}\binom{t}{(t-i)/2},
 \qquad H_{t,z}=\sum_{0\le i\le u(t)+z\sqrt t} a_{t,i}U_i(x,\cdot)
\]
with invalid binomial coefficients zero. In counting norm,
\begin{equation}\label{eq:metric-accurate}
 \left|N^\alpha\rho^t\|H_{t,z}\|_p-D_p(x,t)\right|
 \le C e^{-c z^2}D_p(x,t).
\end{equation}
Uniformly for integer $|h|=O(\log t)$ with both times in the interval,
\[
 D_p(x,t+2h)=(1+o(1))e^{-2h\lambda}D_p(x,t).
\]
\end{theorem}

Thus the sufficient radius in \eqref{eq:metric-time} is of order
$\min\{\sqrt{\log N},1/(2-p)\}$.
If two roots agree to radius $1\le R\le r_0$ and have identical
parameters, \eqref{eq:radiusgrowth} bounds their time difference by
$\frac{3}{2\lambda}\log(r_0/R)+O(1)$.
Formula \eqref{eq:metric-accurate} uses a ball reaching the center
of a tilted binomial distribution and a prescribed number of its
standard deviations. Both formulas allow maximization over starts.

\begin{proof}
All row norms in the proof are for counting measure unless indicated.
Let $E$ project onto the trivial eigenspaces and
$Z_i=(U_i(I-E))(x,\cdot)$.
Recall the nonnegative matrices $M_j$ counting walks without immediate
reversals. The path recurrence gives
\begin{equation}\label{eq:metric-NB}
 U_i=\sum_{k=0}^{\lfloor i/2\rfloor}q^{-k}q^{-(i-2k)/2} M_{i-2k}.
\end{equation}
In particular the row sum of $U_i$ is $O_q(e^{Ti})$.
Put $D=\sqrt t+\theta t$ and $B=\sqrt{r W_r}$.
We first claim, for $0\le H\le t$ and arbitrary $|c_i|\le1$, that
\begin{equation}\label{eq:metric-gram}
 \left\|\sum_{i=0}^H c_i Z_i\right\|_2
 \le C B(1+H/r)^2 e^{C H/D}.
\end{equation}
For $H\le c_1 L$ with sufficiently small fixed $c_1$, remove the
orthogonal projection for the upper bound, separate the two parities,
and use $U_i U_j=\sum_{k=0}^{\min(i,j)}U_{i+j-2k}$.
For each $l$, the coefficient of $U_{2l}$ in either squared sum is
at most $C(H+1)(l+1)$ in absolute value, since $|i-j|\le2l$.
The squared norm is thus $O((H+1)W_H)$.
In \eqref{eq:radiusgrowth} the exponential factor can here be
$\exp(C H/D)$ instead of $\exp(C H/\sqrt L)$ because
the only spectral cost in that proof comes from
$\operatorname{arcosh}(1+K/(L+\theta^2L^2))\le C/D$.
Using this comparison for $H\ge r$ and monotonicity otherwise proves
\eqref{eq:metric-gram} for the short range.
For larger $H$ double the range a bounded number of times via
\[
 U_{s+k}=2T_s(P/\rho)U_k+U_{s-k-2}\quad(0\le k<s),\qquad U_{-1}=0.
\]
Each new sum is controlled by three sums on indices below $s$, with
operator cost at most $2e^{Cs/D}$ on the nontrivial spectrum.
This proves \eqref{eq:metric-gram}.

\paragraph{Translated blocks.}
Let $I_j=[jr,(j+1)r)$ with integer indices. Group vertices by
$\ell r\le\operatorname{dist}(x,y)<(\ell+1)r$, extending the last
group, $\ell=\lfloor L/(2Tr)\rfloor$, to infinity.
Write $S_\ell$ for the group on the allowed class. Each has size at most
$C e^{2T(\ell+1)r}$.
For $|c_i|\le1$, $i\le t$, one has
\begin{equation}\label{eq:metric-shift}
 \left\|\sum_{i\in I_j}c_i Z_i\right\|_{\ell^2(S_\ell)}
 \le C B
 \begin{cases}
 (1+j-\ell)^2 e^{C(j+1)r/D},&j\ge\ell,\\
 e^{-T(\ell-j-1)r},&j<\ell.
 \end{cases}
\end{equation}
For $j<\ell$ the unprojected rows vanish on $S_\ell$ and the
trivial projections cost in total at most $C e^{T(j+1)r}/\sqrt N$.
For $j\ge2\ell$ use \eqref{eq:metric-gram}.
In the remaining case write $s=\ell r$, $i=s+k$, $0\le k<s$,
and use the preceding polynomial identity. The rows of $U_{s-k-2}$
vanish on $S_\ell$ and their summed projections cost
$O(e^{Ts}/\sqrt N)=O(1)$.
Apply \eqref{eq:metric-gram} to the sum of $U_k(I-E)$ for
$k<(j-\ell+1)r$, then use the operator norm of $T_s(P/\rho)$.
This proves \eqref{eq:metric-shift}.

\paragraph{Upper bound with relative tails.}
Write $u=u(t)$ and $\beta=\max(\theta,t^{-1/2})$, so
$r\asymp1/\beta$. The expansion in $U_i$ gives
\[
 \rho^{-t}(P^t(x,\cdot)-\nu_t)=\sum_{i=0}^t a_{t,i} Z_i.
\]
Indeed multiplying the cosine expansion of $\cos^t$ by the sine and
subtracting neighboring binomial coefficients yields $a_{t,i}$.
Tilting the fair signs to mean $\tanh\theta$ gives
\begin{equation}\label{eq:metric-tilt}
 a_{t,i}\le C(\cosh\theta)^t e^{-\theta i}
        \frac{\beta}{\sqrt t}e^{-c(i-u)^2/t}.
\end{equation}
On the parity of $t$ at $u+\sqrt t\le i\le u+8\sqrt t$ this holds
in reverse with a fixed positive constant. These estimates follow
from Stirling's formula in a compact interior interval of proportions,
and the exponential tail bound outside it. For the upper bound use
$(i+1)/t\le C\beta(1+|i-u|/\sqrt t)$ and decrease $c$.

We show that for any subset of indices satisfying $|i-u|\ge z\sqrt t$,
$z\ge0$,
\begin{equation}\label{eq:metric-outer}
 \left\|\sum_{i\text{ in subset}} a_{t,i}Z_i\right\|_p
 \le C e^{-cz^2}(\cosh\theta)^t\frac{\beta}{\sqrt t}
                      B(\sqrt t/r)^{1/p}.
\end{equation}
The cost of passing from $2$ to $p$ on $S_\ell$ is at most
$C e^{\theta\ell r}$ since $\theta r$ is bounded.
On $I_j$ use \eqref{eq:metric-tilt}, saving a factor $e^{-cz^2}$,
and apply \eqref{eq:metric-shift} after dividing by the largest
coefficient. The additional factor $e^{C(j+1)r/D}$ is absorbed by
decreasing the Gaussian exponent since $D\ge \sqrt t+u$.
After removing $C e^{-cz^2}(\cosh\theta)^t\beta B/\sqrt t$, the
bound on group $\ell$ is
\[
 \sum_{j\ge0} e^{-c(jr-u)^2/t}
 \begin{cases}
 (1+j-\ell)^2 e^{-\theta(j-\ell)r},& j\ge\ell,\\
 e^{-(T-\theta)(\ell-j-1)r},& j<\ell.
 \end{cases}
\]
If $\theta\ge t^{-1/2}$ both kernels are summable in the difference
with a uniform bound since $\theta r\ge1$ and $T-\theta\ge c_\eta$.
The triangle inequality for shifts in $\ell^p$ proves
\eqref{eq:metric-outer}. Otherwise $r\asymp\sqrt t$ and
$u\le\sqrt t$, so summing the first case over all $j,\ell$ costs a
bounded constant directly. This proves \eqref{eq:metric-outer} in full.
The last three factors after $(\cosh\theta)^t$ in that display satisfy
\[
 \frac{\beta}{\sqrt t}B(\sqrt t/r)^{1/p}
 \asymp t^{-\alpha/2}\frac{\sqrt{W_r}}r
\]
because $r^{1/2-1/p}=e^{-\theta\log r/(2T)}\asymp1$.
Taking $z=0$ gives the upper bound.

\paragraph{Transport of a short block.}
Set
\[
 F=\sum_{0\le i\le r,\ i\text{ even}} q^{-i/2} M_i(x,\cdot).
\]
We claim $\|F\|_2\ge c B$.
Indeed by \eqref{eq:metric-NB} the sum of the even rows $U_i(x,\cdot)$
through $r$ is at most $(1-1/q)^{-1}F$ entrywise.
Its squared norm is at least $c r W_{\lfloor r/4\rfloor}$ for
$r\ge4$, by the same coefficient count as for $H_s^2$ in
Theorem~\ref{thm:radiuspositive}, with $s=\lfloor r/2\rfloor+1$.
Use \eqref{eq:radiusgrowth} to compare this with $rW_r$.
Bounded $r$ follows from $F(x)\ge1$ and $W_r=O_q(1)$ in that range.

Extend each path in $F$ by $j\ge1$ steps without immediate reversal,
including at the join, with extra weight $q^{-j/2}$.
For each old endpoint $y$ these extensions give total mass at least
$q^{j/2}F(y)$ on at most $Cq^j$ endpoints. Their $p$-norm is thus at
least $c e^{\theta j}F(y)$. By nonnegativity, addition over $y$ loses
nothing in the sum of $p$-th powers, and $\|F\|_p\ge\|F\|_2$.
For fixed $j$ the prefix is determined by the resulting path length.
Consequently
\[
 \left\|\sum_{0\le i\le r,\ i\text{ even}} U_{j+i}(x,\cdot)
 \right\|_p\ge c e^{\theta j} B .
\]
Choose disjoint intervals $[j,j+r]$ inside
$[u+\sqrt t,u+8\sqrt t]$, starting on the parity of $t$.
There are at least $c\sqrt t/r$ such intervals.
The lower estimate in \eqref{eq:metric-tilt} on each, with
$e^{-\theta r}\asymp1$, and addition of $p$-th powers across intervals
give the matching lower bound for the positive uncentered sum of
these terms.

\paragraph{Centering and time comparison.}
Strict convexity gives a uniform gap
\[
 \frac{2T\,u(t_0)}L=
 \frac{(T-\theta)\tanh\theta}{\log\cosh T-\log\cosh\theta}<1
\]
on the indicated compact range of $\theta$.
Hence for a small fixed $\delta>0$, throughout $|t-t_0|\le c_0 L$ one
has $u(t)+\delta t\le(1-\delta)L/(2T)$ after decreasing $c_0$.
For any subset of indices up to $u+\delta t$, the density norm
of the discarded trivial projection, including the factor $\rho^t$,
is at most $C e^{-c L}$. In fact it is bounded by
$C\rho^t\sum_{i\le u+\delta t} a_{t,i} e^{Ti}$.
For this estimate choose $\delta$ small enough that
$u+\delta t\le(\tanh T-\delta)t$, and tilt the binomial to $T$.
The resulting lower tail is exponentially small.
After reducing $c_0$ this error is exponentially small also relative
to the right side of \eqref{eq:metric-distance}, since $W_r\ge1$.
The centered remainder beyond $u+\delta t$ is exponentially small by
\eqref{eq:metric-outer}. Positivity and the transported blocks now give
the lower bound in \eqref{eq:metric-distance}. The same estimates with
the cutoff $u+z\sqrt t$ prove \eqref{eq:metric-accurate}.

For comparison at $t$ and $t+2h$, keep the same indices
$|i-u(t)|\le\sqrt{t\log t}$ at both times.
The relative errors tend to zero by \eqref{eq:metric-outer} and the
projection estimate. On these indices, for nonzero coefficients,
\[
 \frac{a_{t+2,i}}{a_{t,i}}
 =\frac{(t+1)(t+2)}{(t+2-i)(t+4+i)}
 =(\cosh\theta)^2\big(1+O(\sqrt{(\log t)/t})\big).
\]
Iteration over $O(\log t)$ steps and positivity give the ratio assertion.
Finally $1\le W_r\le C r^3$ for the radii considered, by
\eqref{eq:radiusgrowth}. The correction to $t_0$ in
\eqref{eq:metric-time} is therefore $O(\log L)$.
Throughout that smaller window $r(t)\asymp r_0$ and
$W_{r(t)}\asymp W_{r_0}$ by the same growth bound.
Contraction and \eqref{eq:metric-distance} bracket the threshold by
a bounded number of steps, proving the theorem.
\end{proof}
\section{A spectral band and volume growth determine the transition near one}
\label{sec:metric-entropic}

The data needed here contain no entries of the transition matrix near the
start. Even the $O(1)$ location of the transition when
$(p-1)\sqrt{\log N}$ is of order one is universal.
The proof uses signed polynomials. It needs no positivity of individual
terms and no description of a covering space.

Let $P$ be a finite irreducible reversible kernel of period $d\in\{1,2\}$
with stationary law $\pi$. Write $\mu=\pi/\pi(x)$,
$N=1/(d\pi(x))$ and compare the row from $x$ at time $t$ with
$\nu_t=d\pi$ on the allowed class and zero elsewhere.
Write $f_t=P^t(x,\cdot)/\nu_t$ on this class,
$D_p=\|f_t-1\|_{L^p(\nu_t)}$, and
$I=\int f_t\log f_t\,d\nu_t$. Thus $D_1$ is twice total variation.
Assume, for fixed $a,T>0$, $b\ge0$, $C<\infty$, that
\begin{equation}\label{eq:metric-band}
 b+a\cosh T=1,\qquad
 \operatorname{spec}(P)\setminus\{-1,0,1\}\subset[b-a,b+a],\qquad
 \mu(B_j(x))\le C e^{2Tj}\quad(j\ge0).
\end{equation}
Require $b=0$ if $d=2$. Distances count edges of positive transition
probability. The hypothesis concerns volume only from the specified root.
The constants can be uniform on compact parameter sets with the same
choice of $b=0$ or $b>0$. The bound on volume is automatic for
$j\ge (\log N)/(2T)$ upon increasing $C$ to at least two.

Put $\kappa=2T$, $F(u)=b+a\cosh u$,
$v_u=(\log F)'(u)$, $\sigma_u^2=(\log F)''(u)$, and
\[
 R=R(t)=\frac{\log N-\tfrac12\log t}{\kappa},
 \qquad z_u=\frac{R-v_ut}{\sigma_u\sqrt t}.
\]
For $p=1+s$, $s\ge0$, let $\tau=T-\kappa s/p$,
$\lambda=-\log F(\tau)$ and
$\bar v=\lambda/(T-\tau)$, interpreted as $v_T$ at $s=0$.
Write $t_*$ for the unique positive solution of $R(t_*)=\bar v t_*$,
and $\Phi$ for the standard normal distribution function.

\begin{theorem}\label{thm:metric-entropic}
Under \eqref{eq:metric-band}, as $N\to\infty$ and $s\to0$,
uniformly for $|t-t_*|\le A/(s+t_*^{-1/2})$ with fixed $A$,
\begin{equation}\label{eq:metric-profile}
 D_p(x,t)^p
 =\Phi(z_T)^p+e^{s\kappa R-p\lambda t}\Phi(z_\tau)
   +O_A(s+t^{-1/2}).
\end{equation}
For fixed $0<\epsilon<2$, the first time with $D_p\le\epsilon$ differs by
$O_\epsilon(1)$ from the unique real $t>0$ at which the sum of the
two main terms equals $\epsilon^p$.
In particular the first time with total variation at most $0<\delta<1$
is, for $L=(\log N)/\kappa$,
\[
 \frac L{v_T}-\frac{\sigma_T\Phi^{-1}(\delta)}{v_T^{3/2}}\sqrt L
 -\frac{\log L}{2\kappa v_T}+O_\delta(1).
\]
For relative entropy, if $z=(v_Tt-L)/(\sigma_T\sqrt t)>0$ and
$z^2=\log t-2\log\log t+w+o(1)$ with fixed $w\in\mathbb R$, then
\[
 I(x,t)\longrightarrow
 \frac{\kappa\sigma_T}{\sqrt{2\pi}}e^{-w/2}.
\]
\end{theorem}

The two terms in \eqref{eq:metric-profile} have different origins. Most
of the reference measure sees a deficit. A small ball carries the excess,
with a different normal distribution after weighting by its density.
For example, if $s\sqrt t\to c\ge0$ and $z_T\to z$, the limit is
\[
 \Phi(z)+\exp\{\kappa c\sigma_T z+(\kappa c\sigma_T)^2/2\}
             \Phi(z+\kappa c\sigma_T).
\]
This follows by Taylor expansion of $\log F$ at $T$.

\subsection*{A signed expansion and a bound for its remainder}
Write $m=t-1$. For $u$ near $T$, let $S_m$ under $\mathbb P_u$ be a sum
of $m$ independent increments taking $1,0,-1$ with respective
probabilities $ae^u/(2F(u)), b/F(u), ae^{-u}/(2F(u))$.
Their mean and variance are $v_u,\sigma_u^2$.
Let $w_j=\mathbb P_T(|S_m|=j)$, $\beta_j=\sum_{i\le j}w_i$ and
$h_j=e^{\kappa j}/N$. The possible indices are spaced by
$\Delta=2$ when $b=0$ and $\Delta=1$ otherwise.
Write $T_j$ for the first-kind Chebyshev polynomial and set
\[
 Q_j=P\,T_j((P-bI)/a).
\]
The first factor kills any extra zero eigenvalues. The polynomial identity
\[
 P^t=\sum_{j\ge0}\frac{w_j}{\cosh(Tj)}Q_j
\]
follows by expanding $F(u)^m$ in $\cosh(ju)$, then equating polynomials
in $\cosh u$. The row of $Q_j$ has support in $B_{j+1}$.
At admissible indices its projection to the trivial modes is
$\cosh(Tj)\nu_t$, by evaluating at $1$ and, when present, $-1$.
Every other multiplier has modulus at most one.
Consequently the centered row divided by $\nu_t$ has $L^2(\nu_t)$
norm at most $\sqrt N$. Indeed the initial density in $L^2(\pi)$
has norm $\pi(x)^{-1/2}$ and switching to the allowed class divides
this norm by $\sqrt d$.

Put $A_j=B_{j+1}(x)$ intersected with that class,
$M_j=P^t(x,A_j)$, and let $E_j$ be the sum of the centered density
terms of degrees indexed by $i>j$, with their coefficients.
Then $\nu_t(A_j)\le C' h_j$, and
\begin{align}
 \|E_j\|_2&\le 2 h_j^{-1/2}
        \sum_{i>j} e^{-T(i-j)}w_i, \label{eq:metric-tail}\\
 f_t&=1-\beta_j+E_j\quad\text{off }A_j,\nonumber\\
 |M_j-\beta_j|&\le C' h_j+
        C'\sum_{i>j} e^{-T(i-j)}w_i.\label{eq:metric-cdf}
\end{align}
The last line integrates over $A_j$, using that the short terms have
total mass $\beta_j$ there. In particular the sum in these bounds is
$O(t^{-1/2})$ by the largest-atom estimate for a lattice sum.

Here and below we use the following elementary uniform estimates.
For increments tilted by $u$ in a fixed small neighborhood of $T$,
each atom at $i$ is bounded by
$Ct^{-1/2}\exp(-c(i-mv_u)^2/t)$. For $i/m$ in a sufficiently small
fixed neighborhood of $v_T$, choose $u'$ with $v_{u'}=i/m$.
There is a matching estimate from below at the mean under $u'$,
of order $t^{-1/2}$ at an admissible $i$. Indeed Fourier inversion on
$[-\pi/\Delta,\pi/\Delta]$ gives this estimate uniformly by rescaling
near zero, since the centered characteristic function has logarithm
$-\sigma_{u'}^2\xi^2/2+O(|\xi|^3)$ there and modulus bounded below
one away from zero. The same integral in absolute value bounds all
atoms by $O(t^{-1/2})$. Undoing the tilt gives the Gaussian upper bound
in the indicated neighborhood by strict convexity, and the usual
exponential bound outside it absorbs the prefactor. The same tilt yields
\begin{equation}\label{eq:metric-wratio}
 w_i\le C w_j e^{T(i-j)/2}\quad(i\ge j),\qquad
 w_{j+\Delta}\asymp w_j
\end{equation}
for admissible $j$ sufficiently close to $mv_T$ in proportion.
Indeed choose $u'$ at $j/m$, so $|T-u'|<T/2$, and use
$w_i=(1+e^{-2Ti})\mathbb P_T(S_m=i)$ for $i>0$.
The neighboring lower bound follows by tilting at the neighboring index.

\subsection*{The two contributions to the norm}
Let $J$ be the largest admissible index at most $R$. In the window of the
theorem, $J/t\to v_T$, $h_J\asymp t^{-1/2}$, and
$e^{s\kappa R-p\lambda t}\asymp_A1$.
We first prove
\begin{equation}\label{eq:metric-sum}
 D_p^p=\beta_J^p+\sum_{j\le J} h_j^{-s} w_j^p
        +O_A(s+t^{-1/2}).
\end{equation}

On the complement of $A_J$, expand $|\beta_J-E_J|^p$ around
$\beta_J$. For $y>0$, $1\le p\le3/2$ the absolute error after the
linear term in $|y-u|^p$ is at most $C y^{p-2}u^2$,
by Taylor expansion if $|u|\le y/2$ and direct comparison otherwise.
The integral of $E_J$ on the complement is the negative of its integral
on $A_J$, hence $O(t^{-1/2})$ by \eqref{eq:metric-tail}.
The quadratic error integrates to $O(t^{-1/2})$ too. To see this put
$y_0=(mv_T-J)_+/\sqrt t$. Then
\[
 w_J\le C t^{-1/2}e^{-c y_0^2},\qquad
 \beta_J\ge c w_J\sqrt t/(1+y_0).
\]
For the latter bound take the preceding $c\sqrt t/(1+y_0)$ admissible
indices. Their probabilities are comparable to $w_J$ by tilting at
$J/m$, using the uniform local estimate within $O(\sqrt t)$ of the
tilted mean. Here $(J-mv_T)_+=O_A(\sqrt t)$ since
$\bar v\le v_T$. Now
$\beta_J^{p-2}\|E_J\|_2^2\le C\sqrt t\,w_J^2/\beta_J$
by \eqref{eq:metric-wratio}. This proves the claimed outer contribution,
including the cost of replacing $\nu_t(A_J^c)$ by one.

On $A_J$ we can replace $|f_t-1|^p$ by $f_t^p$ at cost
$O(t^{-1/2}+s)$, since the pointwise difference is at most
$C(1+f_t^s)$ and $\int_{A_J} f_t^s\,d\nu_t\le\nu_t(A_J)^{1-s}$.
The last power is $O(t^{-1/2}+s)$, for instance by differentiating in
$s\le1/2$. Use shells $A_j\setminus A_{j-\Delta}$ with mass
$m_j=M_j-M_{j-\Delta}$. Discard an initial block below
$j_0=(v_T-\delta)t+O(1)$ for a small fixed $\delta>0$,
rounded to the lattice. Its mass is exponentially small by
\eqref{eq:metric-cdf} and concentration. Its $p$-moment is exponentially
small by interpolation with $\int f_t^2\,d\nu_t\le N$
and $s=o(1)$. Its contribution to the sum in \eqref{eq:metric-sum} is
also exponentially small.

On the remaining shells \eqref{eq:metric-tail}--\eqref{eq:metric-wratio}
give, with $u_j=w_j+h_j$,
\[
 |M_j-\beta_j|\le C u_j,\qquad m_j\le C u_j,\qquad
 \int_{A_j\setminus A_{j-\Delta}} f_t^2\,d\nu_t
 \le C h_j^{-1}u_j^2 .
\]
Jensen and interpolation bound this shell moment between
$C^{-s}h_j^{-s}m_j^{1+s}$ and
$C^s h_j^{-s}m_j^{1-s}u_j^{2s}$.
For $0\le r\le C$, $r^{1\pm s}=r+O_C(s)$.
Thus the moment is
\[
 (u_j/h_j)^s m_j+O\big(s h_j^{-s}u_j^p\big).
\]
Replacing $u_j$ in the main factor by $w_j$ costs
$O(s h_j^{-s}w_j^p+h_j)$, by separating $h_j\le w_j$ and
$h_j>w_j$. The sum of $h_j$ up to $J$ is $O(t^{-1/2})$.
Also $\sum h_j^{-s}w_j^p=O_A(1)$ in this range, by the tilt calculation
below. Finally sum $(w_j/h_j)^s(m_j-w_j)$ by parts. Consecutive
weights differ by at most $Cs$ times themselves by
\eqref{eq:metric-wratio}, and
$(w_j/h_j)^s|M_j-\beta_j|\le C(h_j^{-s}w_j^p+h_j)$.
The upper boundary costs $O(t^{-1/2})$ since $w_J=O(t^{-1/2})$,
and the lower boundary is exponentially small.
This proves \eqref{eq:metric-sum}.

For $j\ge j_0$ the change of measure gives
\[
 h_j^{-s} w_j^p
 =(1+O(e^{-ct}))\,e^{s\log N-p\lambda m}\,
                       \mathbb P_\tau(S_m=j)^p .
\]
If $g_j=\mathbb P_\tau(S_m=j)$, then
$\sum_j |(\sqrt t\,g_j)^s-1|g_j=O(s)$.
Indeed $r|r^s-1|\le C s\sqrt r$ on the bounded range
$r=\sqrt t\,g_j$, and the Gaussian bound sums after division by
$\sqrt t$. This proves the boundedness used above, since
$t^{-s/2}e^{s\log N-p\lambda m}=e^{s\kappa R-p\lambda t+O(s)}$.
Berry--Esseen at both tilts, with $m=t-1$ and $J=R+O(1)$, now gives
\eqref{eq:metric-profile}. The two roundings cost $O(t^{-1/2})$.

\subsection*{Inverting the profile}
Both terms in the prediction are decreasing near $t_*$.
To specify uniqueness globally, for $t$ with $R\ge0$ each $z_u$ has
negative derivative. When $R<0$, the formula
$2\sigma_ut^{3/2} z'_u=-1/\kappa-R-tv_u$ still gives a negative
derivative for large $N$, since $-R\le (\log t)/(2\kappa)$ there.
For large $N$ the prediction decreases to zero, starting at two when $s=0$ and at infinity otherwise.

Write $k=s\sqrt{t_*}$. At the earlier endpoint of the stated window,
$z_\tau\ge c(k+A/(1+k))$ for $N$ large, since
$\bar v-v_\tau\asymp s$ when $s>0$.
The exponential factor is at least $\exp(cAk/(1+k))$.
If $k\ge A^{-1/2}$ this term times $\Phi(z_\tau)$ diverges as
$A\to\infty$ uniformly in the limit. Otherwise both normal factors
approach one, so the lower limit of the sum is at least two.
At the later endpoint $z_T\le-c(k+A/(1+k))$, and the exponential
factor is bounded by $\exp(-cAk/(1+k))$. For $k<1$ one also has
$z_\tau\le C-cA$. These bounds put the desired level strictly inside
a fixed enlarged window. Throughout that window the absolute derivative
of the prediction is bounded below by $c_A(s+t_*^{-1/2})$.
For bounded $k$ use the first normal factor, and for $k\ge1$ use the
derivative of the exponential factor and $z_\tau\ge-C_A$.
Bracketing the solution by sufficiently many integer steps in each
direction proves the time assertion by contraction. Setting $s=0$
and expanding the equation $z_T=\Phi^{-1}(\delta)$ gives the displayed
total variation formula.

\subsection*{Relative entropy}
Use the same $J$ at the entropy times. Concentration gives
$\beta_J=O(t^{-c})$ for some $c>0$. Off $A_J$,
$\int(f_t-1)^2\,d\nu_t=O(\beta_J^2+t^{-1/2})$
by \eqref{eq:metric-tail}. There
$0\le f_t\log f_t-f_t+1\le(f_t-1)^2$ and the integral of $f_t-1$
is $o(1)$. On each inner shell, including the first with empty
predecessor, \eqref{eq:metric-tail} bounds the second moment by
$C/h_j$. Jensen first with reference measure and then with the
conditional walk law bounds the contribution between
$m_j\log(m_j/(Ch_j))$ and $m_j\log(C/(m_j h_j))$.
The absolute errors from $m_j\log(1/h_j)$ sum to $o(1)$, since
$M_J=O(\beta_J+t^{-1/2})$ and
$-\sum_{j\le J}m_j\log m_j\le M_J\log((t+1)/M_J)$.
By \eqref{eq:metric-cdf},
\[
 \sum_{j\le J}|M_j-\beta_j|
 \le C\left(t^{-1/2}+\beta_J+
             \sum_{i>J}e^{-T(i-J)}w_i\right)=o(1).
\]
Summation by parts costs in addition at most
$O(\log t)|M_J-\beta_J|=o(1)$ at the endpoint.
Restoring the indices $J<j\le L$ costs $O((\log t)^2/\sqrt t)$.
The negative tail of the biased sum is exponentially small.
Replacing $m=t-1$ by $t$ changes the shortfall by $o(1)$ by coupling
one increment. We have proved
\[
 I(x,t)=\kappa\,\mathbb E_T (L-S_t)_++o(1).
\]

For clarity, the local estimate used above gives, for admissible
$i$ with $y=(v_Tt-i)/(\sigma_T\sqrt t)\in[z,\log t]$,
\[
 \mathbb P_T(S_t=i)=(1+o(1))\frac{\Delta}{\sigma_T\sqrt{2\pi t}}
                                    e^{-y^2/2}.
\]
Indeed tilt to mean $i/t$, use Fourier inversion at the mean, and
Taylor expand the exponent with error $O((\log t)^3/\sqrt t)$.
The larger deviations contribute $o(1)$ by concentration.
After division by
$\sigma_T\sqrt t\,e^{-z^2/2}/(\sqrt{2\pi}\,z^2)$ the shortfall sum
is a Riemann sum in $u=z(y-z)$ for
$u e^{-u-u^2/(2z^2)}$ on $[0,\infty)$, with mesh tending to zero and
tails dominated by $u e^{-u}$. Its limit is one. This proves the
entropy assertion.

\paragraph{Spectral slack and examples.}
An outward error $O(1/\log N)$ in either end of the band can be
absorbed by increasing $a$ by this order and decreasing $T$ to keep
$b+a\cosh T=1$. This changes $e^{2Tj}$ by a bounded factor up to
$j=O(\log N)$, and the bound on total volume handles all larger $j$.
The predictions apply with the adjusted parameters. In particular
they hold for regular walks with nontrivial adjacency spectrum within
$O(1/\log n)$ of the Ramanujan interval, and for a fixed holding
probability on nonbipartite such walks. For the two-step walk on a side
of a bipartite graph of degrees $K+1,k+1$, put
$D=(K+1)(k+1)$, $a=2\sqrt{Kk}/D$,
$b=(K+k)/D$, $T=\tfrac12\log(Kk)$. If every positive singular value
of the biadjacency matrix except the top lies between
$\sqrt K-\sqrt k$ and $\sqrt K+\sqrt k$ ($K\ge k\ge2$), then
\eqref{eq:metric-band} follows by squaring the singular values and
counting paths without immediate reversals. No restriction on the
multiplicity of zero is needed. In all examples the reference law and
time unit are those of the kernel to which the theorem is applied.
\section{Random lifts of a weighted graph}\label{sec:weighted-lifts}

Fix a connected finite simple graph $H$ of minimum degree at least
three and put a positive conductance on each edge. The walk chooses a
neighbour in proportion to the conductance. Lift the graph and its
weights to an $n$-sheeted cover, with total size $n|H|$.
Let $\rho$ be the operator norm of the walk on the universal covering
tree, in the reversible measure. For $2\le p\le\infty$ set
\[
 B_p(t)=\min\{\sqrt t,1+1/(p-2)\},\qquad
 \alpha=1-1/p
\]
with the limiting conventions. Time is in single steps, and in period two
we use the stationary law conditioned on the allowed side.
All implicit constants here may depend on the fixed weighted base.

\begin{theorem}\label{thm:weighted-lifts}
Take independent uniform permutations for the edges of $H$, one per
unoriented edge with the inverse in the reverse direction.
With probability tending to one the lift is connected, has the period of
$H$, and simultaneously at all roots, for all $2\le p\le\infty$,
\[
 t_{p,x}(\epsilon)=
 \frac{\alpha\log n-\tfrac32\log\log n
 +(1+1/p)\log B_p(\log n)}{\log(1/\rho)}
 +O_{H,\epsilon}(1).
\]
Here $\epsilon>0$ is fixed. In a window of width $O(\log\log n)$
about $\alpha\log n/\log(1/\rho)$, a ball of radius
$O(\sqrt{\log n\log\log n})$ also predicts the distances with
relative error $o(1)$. In fact along either parity
$D_p(x,t+2h)/D_p(x,t)=(1+o(1))\rho^{2h}$ throughout this window.
\end{theorem}

The base may have nontrivial eigenvalues strictly above $\rho$.
For example, join two copies of $K_4$ by an edge of small
conductance, all other conductances being one. The difference of the
two copy indicators has Rayleigh quotient tending to one as the
conductance tends to zero. The tree norm tends to $2\sqrt2/3$,
since deleting the joining edges in the cover leaves a union of
cubic trees and changes the symmetric walk matrix by $o(1)$ in
maximum absolute row sum. The extra mode can thus be separated from
the tree spectrum by a fixed positive amount.

\subsection*{The tree estimate}
Write $A$ for the symmetric form of the tree walk, whose entries
are $\sqrt{P(u,v)P(v,u)}$. Then $0<\rho=\|A\|<1$.
Indeed each finite set has at least its size in boundary edges by
the degree bound. Applying this to level sets of $|f|^2$ and integrating
shows that $\sum_{uv}||f(u)|^2-|f(v)|^2|\ge\sum_v|f(v)|^2$
for finitely supported $f$, counting undirected edges once.
Cauchy--Schwarz, bounded degrees and comparability of all conductances
to one give a positive gap in the Dirichlet form. Nonnegativity bounds
the operator norm by the top of the spectrum.

We give details of the tree calculation to track uniformity as $p$
approaches two. The familiar $t^{-3/2}$ return estimate for periodic
trees is related to the local limit theory of Nagnibeda and Woess
\cite{nagnibeda}. Set $W=A/\rho$, with edge entries $w_e$.
For an oriented base edge $e=(u,v)$ let $g_e(z)$ be the diagonal
resolvent of $W$ at a lift of $v$ in the forward branch cut off by
this edge, for $z>1$. Write $G_v(z)$ for the full diagonal resolvent.
Use $e\to l$ for consecutive edges without reversal and $\bar e$
for the reverse. Splitting at the root by the Schur complement gives
\begin{equation}\label{eq:wl-branch}
 g_e(z)^{-1}=z-\sum_{e\to l} w_l^2g_l(z),\qquad
 G_v(z)=\frac{g_e(z)}{1-w_e^2g_e(z)g_{\bar e}(z)}.
\end{equation}
Every $g_l(z)$ is bounded at $1$ by the first equation for a
predecessor. Its limit $g_l$ is strictly positive by the resolvent
series. Put $M_{el}=g_e^2 w_l^2\mathbf1_{e\to l}$.
This matrix is irreducible. After deleting an edge each endpoint can
reach a cycle in its remaining component, by minimum degree two.
An excursion to that cycle, around it and back makes it possible
to reverse the deleted edge without immediate reversal. Connectivity
now gives irreducibility.

For $z>1$ the matrix $M(z)$ formed with $g_e(z)$ has Perron root
less than one, by differentiating \eqref{eq:wl-branch} to get
$(I-M(z))(-g'(z))=(g_e(z)^2)_e$ with $-g'(z)>0$.
Hence the Perron root at one is at most one.
All full limits $G_v$ are finite. Otherwise \eqref{eq:wl-branch}
propagates divergence to every vertex and gives
$w_e^2g_eg_{\bar e}=1$ on all edges. But $M$ is similar to
$D_{el}=\mathbf1_{e\to l}d_l$ with $d_l=w_l^2g_l^2$.
Then $d_ld_{\bar l}=1$, so the sum of $\prod d_l$ over paths of
length $r$ without reversals is at least their number, by pairing each
with its reversal. This number grows at least as $2^r$, contradicting
the bound on the Perron root.

The Perron root is exactly one. Otherwise the implicit function
theorem continues all branch and full diagonal resolvents analytically
and real-valuedly across one. This would leave a spectral gap about
one, which is impossible for $W$. Indeed integrating the negative
imaginary part of each diagonal resolvent at height $\eta$ over
a short real interval gives $o(1)$ as $\eta\downarrow0$, whereas
the spectral integral of the Poisson kernel gives at least a fixed
multiple of the spectral mass on the middle half of that interval.
The common interval can be chosen over finitely many types, and a
spectral projection with all diagonal entries zero vanishes.

For $h>0$ small set $z=1+h$, $\delta_e=g_e-g_e(z)$. Subtracting the
recursions gives
\[
 ((I-M)\delta)_e=h g_e^2-\frac{\delta_e^2}{g_e(z)}.
\]
Multiplication by a positive left Perron vector gives
$\|\delta\|_2\asymp\sqrt h$. Since
$\delta_e=g_e g_e(z)(h+\sum_{e\to l}w_l^2\delta_l)$,
irreducibility gives $\delta_e\asymp\sqrt h$ for every type,
and likewise $G_v-G_v(z)\asymp\sqrt h$ by the full recursion.

For any of these diagonal spectral measures write $x=1-\lambda$
and denote the resulting measure by $\eta$. We have
\[
 D(h)=\int\frac{h}{x(x+h)}\,d\eta(x)\asymp\sqrt h.
\]
Thus $\eta([0,h])\ll h^{3/2}$. Conversely take a large constant
$K$ so that $D(h)-D(h/K)\gg\sqrt h$.
The contribution from $x>Bh$ is at most $2D(Bh)/B$, negligible for
large fixed $B$. On the remainder the difference of integrands is
at most $K/h$, giving $\eta([0,h])\asymp h^{3/2}$ after rescaling.
Symmetry of the spectral measures by bipartiteness now gives
diagonal powers comparable to $(j+1)^{-3/2}$ at even times $j$,
and zero at odd times. For the upper bound sum the spectral integral
in intervals of width $1/j$ from the two edges, using exponential
decay in the interval index. The first interval gives the lower bound.

For tree vertices $x,y$ at distance $r$ define
\[
 c_e=w_e\sqrt{g_eg_{\bar e}}<1,\qquad
 C(x,y)=\prod_{e\in[x,y]}c_e .
\]
The generating function $\sum_{j\ge0}W^j(x,y)z^{-j-1}$ equals
$G_x(z)\prod_{e\in[x,y]}w_e g_e(z)$ by successive elimination
along the path. At one its value is
$\sqrt{G_xG_y}C(x,y)$ by \eqref{eq:wl-branch}.
Dividing by this value shows that $W^t(x,y)$ equals that value
times the probability that $r+1$ independent nonnegative even
variables sum to $t-r$. These are the diagonal power sequences
just obtained, each normalized to total mass one. We claim
\begin{equation}\label{eq:wl-point}
 W^t(x,y)\ll (r+1)t^{-3/2} C(x,y)
\end{equation}
for $t\ge1$, with a matching lower bound if $r\le c\sqrt t$
and $t-r$ is even, for small fixed $c>0$.

Here are the convolution details. Divide the variables by two,
so each has probabilities comparable to $(k+1)^{-3/2}$ for $k\ge0$.
For $m$ such variables their sum has maximum atom $O(m^{-2})$.
Indeed each characteristic function $\phi$ satisfies
$1-|\phi(\theta)|^2\gg\sqrt{|\theta|}$ on $[-\pi,\pi]$
by pairing zero with indices of order $1/|\theta|$ when $\theta$
is small and with one otherwise. Integrate the product in modulus.
This suffices when $m=r+1\ge c\sqrt t$. Otherwise the target
$k=(t-r)/2$ is comparable to $t$ for large $t$.
For an upper bound group according to the largest summand lying in
$(L/2,L]$ with $L=k/2^j\ge1$. Choose its index, then condition on
the others, paying $O(mL^{-3/2})$ for the specified value. The other
summands must be at most $L$ and total at least $k-L$, an event of
probability at most $\exp(1-k/L+Cm/\sqrt L)$ since
$\mathbb E[e^{X/L}\mathbf1_{X\le L}]\le1+C/\sqrt L$ for each.
Summing gives $O(mk^{-3/2})$. For the lower bound the other summands
total less than $k/2$ with probability at least one half when $c$ is
small, by a union bound above $k/2$ and Markov's inequality for
truncated variables. Prescribe the remaining summand, at cost at least
a constant times $k^{-3/2}$. These events for the $m$ choices are
disjoint. This proves \eqref{eq:wl-point} and its lower counterpart,
enlarging constants for bounded times.

The sphere sums $\sum_{d(x,y)=r}C(x,y)^2$ are comparable to one
uniformly in $r$. Indeed $C(x,y)^2$ differs from the product of
$d_e$ along the path by a bounded endpoint factor $G_x/G_y$,
and $D$ has a strictly positive right eigenvector of eigenvalue one.
Also $e^{-C_1r}\le C(x,y)\le e^{-c_1r}$ for some $C_1,c_1>0$.
Thus on each sphere the $\ell^p$ norm of $C(x,\cdot)$ lies between
constant multiples of $e^{-C_1(1-2/p)r}$ and $e^{-c_1(1-2/p)r}$.

The $\ell^2$ row norm of $W^t$ is comparable to $t^{-3/4}$ by
the diagonal estimate at $2t$. Together with \eqref{eq:wl-point}
this yields, uniformly for $2\le p\le\infty$,
\begin{equation}\label{eq:wl-row}
 \|W^t(x,\cdot)\|_p\asymp t^{-3/2}B_p(t)^{1+1/p}.
\end{equation}
Indeed for $p-2\le t^{-1/2}$ use the $\ell^2$ bound, since the
right side is then comparable to $t^{-3/4}$. Otherwise sum
$(r+1)e^{-c_1(1-2/p)r}$ in $\ell^p$ to get $O(B_p(t)^{1+1/p})$.
For a lower bound take the correct parity between $cB_p(t)/2$
and $cB_p(t)$ if this contains many indices, and the first allowed
radius otherwise.

\subsection*{One cycle and the finite lift}
The same two-sided estimate \eqref{eq:wl-row} holds on an infinite
cover with exactly one cycle, uniformly in the cycle length and the
position of $x$. Indeed its row is obtained from the tree row by
summing over lifts of each endpoint, so the lower bound follows by
positivity. There are $O(t+1)$ lifts of any endpoint accessible
within $t$ steps. More precisely, a non-reversing path can avoid the
cycle edges, giving at most one path, or else has a forced approach,
one of two directions on the cycle, a number of complete extra turns,
and a forced departure. For the diagonal, the nonconstant paths in
\eqref{eq:wl-point} thus add at most
$O(t^{-3/2}\sum_{r\ge1}(r+1)e^{-c_1r})$, giving the required
$\ell^2$ upper estimate. For $p-2>t^{-1/2}$ use
\eqref{eq:wl-point} again. In each of the two directions the sum
of $(r+1)C(x,y)$ over all extra turns is bounded by a constant
times its value on the shortest representative in that direction.
Indeed an extra length $l$ costs at most $(1+l)e^{-c_1l}$ in ratio.
There are at most three representatives per endpoint and they give
distinct tree vertices over distinct endpoints. Apply the earlier
sphere summation on the tree. The operator norm of the symmetric walk
on this cover is at most $\rho$, since its normalized even diagonal
powers are bounded at every vertex. By the spectral theorem the
projections outside $[-1,1]$ for the normalized operator therefore
have zero diagonal and vanish.

For a finite $n$-lift let $S$ be its symmetric walk matrix and $E$
the orthogonal projection onto functions constant on each fibre.
This space carries the symmetric base walk. Suppose that
\[
 \|S(I-E)\|\le \rho' :=\rho+(\log n)^{-2}.
\]
For large $n$ this forces connectivity and preserves the base period,
by simplicity of $1$ and the multiplicity at $-1$.
Fix $0<c<C<\infty$, consider $c\log n\le t\le C\log n$,
and let $R=\lceil K\sqrt{\log n\log\log n}\rceil$ with $K$
a sufficiently large constant. The degree-$R$ polynomial
\[
 L_t(z)=\mathbb E[T_{|Z_t|}(z)\mathbf1_{|Z_t|\le R}]
\]
uses a simple symmetric walk $Z_t$ on the integers and
$T_j(\cos\theta)=\cos(j\theta)$. The cosine identity and exponential
tail bound give
\[
 \max_{|z|\le1}|L_t(z)-z^t|
 \le 2\exp(-R^2/(2t))\le(\log n)^{-10}.
\]
The modulus of $L_t$ is at most $e^{O_H(R)}$ on $[-1/\rho',1/\rho']$.
Since $\|Ee_x\|_2=n^{-1/2}$, we obtain
\[
 \|e_x^\top(\rho'^{-t}S^t(I-E)-L_t(S/\rho'))\|_2
 \le (\log n)^{-10}+n^{-1/2}e^{O_H(R)}.
\]

If the ball of radius $R$ at $x$ contains at most one cycle,
complete its missing edges with fresh infinite forward branches of
the base types. This produces a tree or a one-cycle cover, with
symmetric matrix $U$ of norm at most $\rho$. The polynomial rows
at the two roots agree. Applying the approximation on the completion
and extending rows by zero on the separate exteriors gives
\[
 \left\|\rho'^{-t}\big[e_x^\top S^t(I-E)-e_x^\top U^t\big]\right\|_2
 \le 2(\log n)^{-10}+n^{-1/2}e^{O_H(R)}.
\]
Passing from the symmetric row to the density norm multiplies its
counting $\ell^p$ norm by $n^\alpha$ up to fixed factors.
More precisely on the allowed class the density norm of a row $z$
in symmetric coordinates is
\[
 d^{-\alpha}\pi(x)^{-1/2}
 \big\|(\pi(y)^{1/p-1/2} z_y)_y\big\|_p ,
\]
where $d$ is the period and $\pi(y)=\pi_H(\bar y)/n$ for base type
$\bar y$. Use the same weights on the completion. The old row
$e_x^\top S^t E$ after removing the two possible trivial modes
contributes $O_H(\gamma^t)$ to the density norm, where $\gamma<1$
bounds the absolute nontrivial spectrum of the fixed base. This follows
directly from the base walk, spread uniformly on each fibre.

In the claimed time window that last error is negligible, since
$n^\alpha\rho^t$ is bounded below by a negative power of $\log n$.
The approximation error is negligible as well by
\eqref{eq:wl-row} and $(\rho'/\rho)^t=1+o(1)$.
Consequently
\[
 D_p(x,t)\asymp n^\alpha \rho^t t^{-3/2} B_p(t)^{1+1/p}.
\]
The density norm above applied to the local row
$z=\rho'^{\,t}e_x^\top L_t(S/\rho')$ predicts the distance
with relative error $o(1)$ there. For the profile, apply
Corollary~\ref{cor:heat-functional} to $U/\rho$, using the weighted
counting norm divided by its largest weight. A finite compression to a
ball containing all walks through the times in question suffices.
The logarithmic loss $s$ in that corollary is $O(\log t)$ by
\eqref{eq:wl-row}, so iterating its ratio estimate over $O(\log t)$
steps gives relative error $o(1)$. Finally monotonicity and fixed
offsets on either side of the stated time give the mixing formula.

Both finite-lift hypotheses hold simultaneously with high probability.
A breadth-first exposure of any one ball, including boundary edges,
uses $M=e^{O_H(R)}=n^{o(1)}$ permutation entries. At each fresh
exposure the conditional probability of meeting an already seen
vertex is at most $O_H(M/(n-M))$. Two such events cost
$O_H(M^4/n^2)$ by a union bound on their positions, so a union
bound over roots gives the one-cycle assertion. For the spectrum use
Chen, Garza-Vargas, Tropp and van Handel
\cite[Theorem~3.9]{cgtv}, a quantitative form of the strong
convergence theorem of Bordenave and Collins \cite{bc}.
Indeed the lifted symmetric walk is the self-adjoint linear polynomial
\[
 \sum_{e=(u,v)} A_{uv}
  (E_{uv}\otimes\Pi_e+E_{vu}\otimes\Pi_e^*)
\]
using one orientation per base edge, its symmetric weight $A_{uv}$,
matrix units $E_{uv}$ and the independent permutation matrices $\Pi_e$.
On the complementary space the permutations are restricted to the
orthogonal complement of constants. Replacing them by free group
translations gives disjoint universal covering trees, since any
non-reversing cycle would produce a nonempty reduced word equal to
the identity. The limiting norm is therefore $\rho$. The full
unitary supremum is at least one by setting every unitary equal to
one. Thus the cited theorem applies with gap $(\log n)^{-2}$,
giving failure probability $O_H(n^{-1}(\log n)^{16}\log\log n)$.
This finishes the proof of Theorem~\ref{thm:weighted-lifts}.

\section{Limits of the conclusions}

For exact regular Ramanujan graphs, Theorem~\ref{thm:exactpair}
forces radius at least of order $\log L$ for bounded time error.
At two the sufficient radius is of order $\sqrt L$.
For fixed $p>2$ even the necessity of the additional
$\sqrt{\log L}$ factor is unresolved on that subclass.
The $32$-regular examples have a much larger spectral bound. Below two the short
time predictor and the longer relative-error predictor have
different objectives. We have no matching general necessity
result for those radii.

A test at a prescribed radius costs the information in that
ball. No oracle for high powers of the full chain is used.
In Theorem~\ref{thm:local} one can also replace the killed
power by the degree-$R$ fair-sign polynomial in the proof of
Lemma~\ref{lem:compare}, at the same order of error. The class
constants need to be known to choose a sufficient radius from
the asymptotic bounds. These theorems concern exact arithmetic
and do not bound numerical conditioning.

The related draft \emph{Concavity of measured heat} strengthens
Corollary~\ref{cor:heat-cont}, replacing $1/\log 2$ by one in
its exponent and proving Sa\u glam's continuous-time conjecture.
The present paper only needs the elementary bound proved here.

\noindent{\footnotesize Preprint generated by OpenAI Codex under
Mack Grenfell's direction. The arguments have undergone computational
checks of selected identities and independent AI reviews of individual
sections. No human verification or peer review is claimed.}
\end{document}